\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[textwidth=152mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{fancyhdr}
\usepackage{xcolor}

\definecolor{crossref}{HTML}{1C4E94}
\definecolor{citegreen}{HTML}{006955}
\definecolor{figurelink}{HTML}{AC440B}
\definecolor{externallink}{HTML}{713780}
\definecolor{equationlink}{HTML}{076480}

\usepackage[colorlinks=true,linkcolor=crossref,citecolor=citegreen,urlcolor=externallink,
  pdftitle={The Capacity of a Spherical Perceptron at Large Negative Margin},
  pdfauthor={Samuil Petkov}]{hyperref}
\newcommand{\figref}[1]{\begingroup\hypersetup{linkcolor=figurelink}%
  \hyperref[#1]{Figure~\ref*{#1}}\endgroup}
\newcommand{\equationref}[1]{\begingroup\hypersetup{linkcolor=equationlink}%
  \eqref{#1}\endgroup}
\makeatletter
\renewcommand{\@biblabel}[1]{\textcolor{citegreen}{\bfseries[#1]}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tail}{\overline\Phi}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The Capacity of a Spherical Perceptron\\[3pt] at Large Negative Margin\par}
\vspace{8pt}
{\large Samuil Petkov\par}
\vspace{2pt}
{\small \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
{\small\href{mailto:samuil.petkov@ens.psl.eu}{\texttt{samuil.petkov@ens.psl.eu}}\par}
\vspace{3pt}
{\small 31 December 2027\par}
\end{center}

\begin{abstract}
How many independent Gaussian inequalities can a single unit vector
satisfy? Let $Y_i$ be independent standard Gaussian vectors in
$\R^{m+1}$ and let $M_*$ be the largest $M$ for which some unit
vector $u$ satisfies $Y_i\cdot u\le T$ for all $i\le M$.
Write $p$ for the standard normal upper tail at $T$ and $L=\log T$.
As $m,T\to\infty$ at arbitrary relative rates, we prove
\[
  pM_*/m=L+\log L+1+\tfrac12\log(\pi/2)+o_{\Prob}(1).
\]
To locate the fluctuations of $pM_*$, we count facets of the Gaussian
convex hull on which the perpendicular from the origin lands within
distance $T$. Near the transition we choose a load at which the expected
count tends to one. Centering there gives the standard Gumbel law
exactly when $m=o(L)$. If $L/m\to c\in(0,\infty)$, several facets
can describe the same region of feasible directions. The limiting
law then has a negative shift. We express it as the logarithm of
a probability and show that it is asymptotic to $-2/(\pi c)$ for
large $c$ and of order $1/c$ in magnitude for small $c$.
We also quantify the gain from using directions outside a growing
eigenspace of least variance under spectral gap and growth assumptions.
\end{abstract}

\section{How many examples can we store?}

A spherical perceptron assigns a score $Y_i\cdot u$ to an example
$Y_i$ using a unit vector $u$. After seeing all the examples we
may choose $u$, but the same choice must work for every example.
Let $Y_1,Y_2,\ldots$ be independent standard Gaussian vectors in
$\R^k$, with $k=m+1$. Fix $T>1$. At load $M$, meaning that we use
the first $M$ examples, feasibility asks whether some $u$ on the
unit sphere $S^m$ satisfies
\begin{equation}\label{event}
 Y_i\cdot u\le T\qquad (1\le i\le M).
\end{equation}
Write $\mathcal F$ for this event and $M_*$ for the last feasible load.
Each new row excludes the spherical cap $\{u\in S^m:Y_i\cdot u>T\}$,
possibly empty. The caps first cover the sphere at load $M_*+1$.
This happens almost surely in finite time. Indeed, the sample eventually
hits the balls of radius $T/2$ about all the points
$\pm 2T\sqrt{k}\,e_i$, where $e_i$ are the coordinate vectors.
Every unit vector has a coordinate of magnitude at least $1/\sqrt{k}$.

Let $\phi$ and $\Phi$ denote the standard normal density and distribution
function. With natural logarithms, put
\[
 L=\log T,\qquad p=\tail(T)=1-\Phi(T),\qquad q=\frac{Mp}{m},\qquad
 q_0=L+\log L+1+\tfrac12\log(\pi/2).
\]
For a direction fixed in advance, $mq$ is the expected number of
violations and $(1-p)^M$ is the probability of none. Our first result
locates the threshold for finding a direction after observing the rows.

\begin{theorem}\label{capacity}
Let $m,T\to\infty$ at arbitrary relative rates. For an absolute
constant $K$ and $w=L^{-1/2}+(\log m)/m$,
\[
 \Prob(\mathcal F)\to
 \begin{cases}
  1&\text{if }q\le q_0-Kw,\\
  0&\text{if }q\ge q_0+Kw.
 \end{cases}
\]
In particular $\Prob(|pM_*/m-q_0|\le (K+1)w)\to1$.
\end{theorem}

\paragraph{Why the margin is negative.}
In the usual storage problem, an example $X_i$ has a label
$\sigma_i\in\{-1,1\}$. A direction stores the example at margin
$\kappa$ if its signed score $\sigma_i X_i\cdot u$ is at least
$\kappa$~\cite{gardner,gd}. A negative margin allows some scores
to lie on the wrong side of zero. For independent Gaussian examples
and independent labels, $Y_i=-\sigma_i X_i$ has the same law as
$X_i$. Taking $\kappa=-T$ gives \equationref{event}.

\paragraph{Which limits are being taken?}
The density is the number of examples per ambient dimension.
At fixed margin one can first let the dimension grow at a given
density and then send the margin to $-\infty$~\cite{stojnic,mzz}.
In this order, Montanari, Zhong and Zhou~\cite{mzz} obtained matching
leading terms. Their upper bound also gives the additive constant
in Theorem~\ref{capacity}, as the calculation below shows.
We obtain a matching lower bound and allow $T$ and $m$ to grow
together at arbitrary rates. Even the choice of dimension in the
normalization matters here. Replacing $m$ by $m+1$ changes $q$
by $q/(m+1)$, which can diverge.

If we increase the required margin for a fixed sample, we reach a
last feasible value. Work on this transition, called \emph{jamming},
studies the constraints that become equalities and the remaining
distances from the margin~\cite{franz,jamming}.
A related algorithmic question asks how to find an approximately
feasible vector. El Alaoui and Sellke~\cite{alaoui} give such an
algorithm under a hypothesis on the inner products attainable by
pairs of solutions.

Two preprints give variational formulas for complementary questions.
One fixes the density above two and asks for the largest feasible
margin~\cite[Part I, Theorem~1.2(ii)]{aronow}. The other fixes the
margin and asks for the limiting storage capacity~\cite[Theorem~1.9, (23)]{fusohn}.
At margin $-1$, OpenAI~\cite{oaijam} reports a feasibility threshold
and limiting laws for the distances from the margin and the forces induced by a
quadratic penalty on violations.

\paragraph{What the upper bound already gives.}
At fixed $T$, let the number of examples per ambient dimension
tend to a constant $\delta$ and put $D=p\delta$.
We use the upper bound of Stojnic~\cite{stojnic} in the form given by
Montanari, Zhong and Zhou~\cite[arXiv v3, Definition~2, (17)--(18) and Theorem~4.2]{mzz}.
Write $\delta_{\mathrm{ub}}(-T)$ for their upper threshold on $\delta$.
To apply their criterion, we need a strict inequality at a density
below the one we want to exclude. In this calculation alone, $c$ and
$u$ are scalar parameters. Take $c=\sqrt{\pi/2}\,D\phi(T)/p$ and
write $u=ct$ for $t>0$.
Their transform satisfies
\[
 \psi_{-T}(-u)=1-p+\int_0^\infty e^{-u z^2}\phi(T+z)\,\dd z
 \le 1-p+\frac{\sqrt\pi\,\phi(T)}{2\sqrt u}.
\]
Multiply their inequality by $c$. The right side is at least
\[
 D+\frac{c^2}{4u}-\frac{D\phi(T)\sqrt\pi}{2p\sqrt u}
 \ge D-\tfrac12,
\]
by completing the square. Fix $\epsilon>0$ and test
$D=q_0+\epsilon/2$. The ratio of the Gaussian upper tail to its
density is Mills' ratio. The bounds in~\cite[(7.8.1)--(7.8.2)]{temme}
at $T/\sqrt{2}$ give $p/\phi(T)\sim 1/T$. Hence the left side equals
$\log c+1/2+o(1)=q_0-1/2+o(1)$ as $T\to\infty$.
Thus $p\delta_{\mathrm{ub}}(-T)\le q_0+\epsilon/2<q_0+\epsilon$
for all sufficiently large $T$. Theorem~4.2 of \cite{mzz}
gives infeasibility with high probability at $p\delta=q_0+\epsilon$
when dimension tends to infinity at each such fixed $T$.

\paragraph{What to count.}
Let $P$ be the convex hull of the examples. The largest score in
direction $u$ is $\max_{y\in P}y\cdot u$, the support function of
$P$ evaluated at $u$. If the origin lies inside $P$, minimizing
this score gives the radius of the largest ball centered at the
origin and contained in $P$. Thus \equationref{event} is feasible precisely
when this radius is at most $T$.

A facet is a face of dimension $k-1$. As the ball expands to meet
a facet, the perpendicular from the origin to its supporting plane
must land on the facet itself. Counting every facet~\cite{blr}
would miss the probability of this contact condition. Two other
well-studied quantities, the probability of containing a prescribed
point~\cite{absorb} and the expected volume~\cite{volumes}, also
give different information from the distance to the nearest supporting
plane. A related contact condition occurs in the study of equal
spherical caps~\cite{bcl}.

For the lower bound we instead start with a direction and select
$m+1$ rows whose scores lie just below $T$. Project the rows onto
the hyperplane perpendicular to the direction, its tangent space.
We require that some strictly positive weights make the sum of
these projections zero. Under this condition the linearized
constraints on a small rotation enclose a simplex. Its volume
measures how much room we have to change the direction. We use
that volume to choose the weights in the counting argument, then
use independent coordinates to correct a small number of violations.

\paragraph{Why the mean count can mislead.}
Theorem~\ref{capacity} controls $pM_*/m$. A change of one in $pM_*$
changes this quantity by only $1/m$, well inside the error bound.
To study fluctuations on that finer scale, count the facets that
pass the contact test within distance $T$. When the origin is in
the interior, feasibility is equivalent to a positive count.

Choose the load near the transition where the mean count tends to
one. If the count converged to a Poisson variable of mean one,
feasibility would have limiting probability $1-e^{-1}$, about $63\%$.
For $L/m\to1$, the numerical value of the upper bound in
Section~\ref{ratio:examples} is about $46\%$. Two facets can describe
a single connected region of feasible directions, as
\figref{fig:contacts} illustrates.

For points sampled uniformly on a fixed sphere, one can study the
radius of the largest uncovered ball~\cite{rs} or all the holes
supported by faces of the sample hull~\cite{holes}. In our problem,
a row with length above $T$ excludes a cap whose angular radius
depends on that length. Both the radii and the dimension vary.
Janson's covering theorem~\cite[Theorem 1.2]{janson} gives a useful
comparison in fixed dimension. For a general approach to extreme
geometric events through Poisson approximation, see~\cite{otto}.

\paragraph{Reading the paper.}
Sections~\ref{facet-upper}--\ref{repair} prove the capacity estimate.
A standard Gumbel variable has distribution function
$x\mapsto\exp(-e^{-x})$. Section~\ref{sec:microfacet} defines the
center through the facet count and shows when the centered load
has this limiting distribution. Section~\ref{ratio:main} treats
$L/m\to c\in(0,\infty)$. Equation~\equationref{absolute}
specifies the additive constant. Section~\ref{ratio:examples}
gives bounds and examples. Section~\ref{anisotropic} then returns
to the capacity scale and asks how much the remaining coordinates
help when some have smaller variance. The proofs for large and
small $c$ appear in Appendices~\ref{app:large} and~\ref{app:small}.

\paragraph{Reduction to a narrow range.}
Take the floor of $m(q_0-Kw)/p$ and the ceiling of $m(q_0+Kw)/p$.
If the smaller sample is feasible and the larger one is not, then
the two counts bracket $M_*$ by monotonicity. Since rounding costs
at most $p/m=o(w)$, it suffices to consider
$q=q_0\pm Kw+O(p/m)$. Throughout that range set
\[
 R=T^2,\quad h=1/\log T,\quad A=hq,\quad
 \Delta=q-\log(Tq)-1-\tfrac12\log(\pi/2).
\]
Then $A\to1$ and $\Delta=q-q_0+o(w)$ since
$\log q-\log\log T=O(h\log(1/h))$.
We keep $k=m+1$ exact in the counting factors. Terms of order
$\log T/m$ need not be small.

\section{The upper bound from the nearest facet}\label{facet-upper}
\paragraph{Which facets count?}
Consider the convex hull of the $M$ rows. By Wendel's
formula~\cite{wendel}, the probability that the origin lies outside
its interior is
$2^{1-M}\sum_{j=0}^{k-1}\binom{M-1}j=o(1)$ as $M/k\to\infty$.
On the complementary event, $\mathcal F$ holds precisely when the
largest ball centered at the origin inside the hull has radius at
most $T$. Wherever this ball touches a facet, the contact point is
the perpendicular foot of the origin on the supporting plane.

Almost surely every facet is a simplex by general position. We call
a set of $k$ rows a \emph{candidate} if its affine span is a hyperplane
at distance $0<z\le T$ from the origin, the perpendicular foot lies
in the convex hull of the selected rows, and all other rows lie on
the open side containing the origin. If the origin is in the interior
and the sample is feasible, every nearest facet is a candidate.
Conversely, the outward unit normal to a candidate is feasible.
The foot condition reduces the expected count by a factor
exponentially small in $k$.

\paragraph{The position of the foot.}
Separate the mean from the row differences by writing the matrix
of the $k$ selected rows as $e g^\top+U D$, where
$e=k^{-1/2}\mathbf1$ and the columns of $U$ form an orthonormal
basis of $e^\perp$. This orthogonal change of coordinates in the row
index gives a vector $g$ and a $(k-1)\times k$ matrix $D$ whose entries
are all independent standard normals. Choose a unit null vector
$n=n(D)$ measurably, for instance by normalizing the vector of signed
maximal minors. The common score $g\cdot n/\sqrt{k}$ along $n$ gives
the distance $z=|g\cdot n|/\sqrt{k}$ of the plane from the origin.

The barycentric coordinates of the foot in this simplex are
\[
 l=(e-Ut)/\sqrt{k},\qquad t=(DD^\top)^{-1}Dg .
\]
Indeed, these coefficients sum to one and their linear combination
of the rows is $(g-D^\top t)/\sqrt{k}$, the projection of the mean
$g/\sqrt k$ onto the normal line. Given $D$, the normal component
of $g$ is independent of its tangent components. The conditional law
of $z$ does not depend on $D$, so $z$ is independent of $(D,t)$.
The sign of $g\cdot n$ is also independent of its magnitude.
Thus orienting the normal as $u=\operatorname{sgn}(g\cdot n)n$
leaves $z$ independent of $(D,t,u)$, which determine the simplex
in $u^\perp$ obtained by translating the foot to the origin.
Conditioning on the foot lying in the simplex preserves this
independence.

\paragraph{The sign probability.}
The foot lies in the simplex precisely when its barycentric coordinates
are nonnegative. Given $D$, the vector $t$ is Gaussian
with covariance $(DD^\top)^{-1}$ and density proportional to
$\det(DD^\top)^{1/2}e^{-\norm{D^\top t}^2/2}$ with constant independent
of $D$. Integrate against the Gaussian law of $D$ by substituting
$D=(I+tt^\top)^{-1/2}D'$. Each of the $k$ columns contributes a
Jacobian factor $(1+\norm t^2)^{-1/2}$ and the determinant in the
density supplies one more. Thus $t$ has density proportional
to $(1+\norm t^2)^{-(k+1)/2}$.

Normalizing the barycentric vector preserves its signs. The map
$v=(e-Ut)/\sqrt{1+\norm t^2}$ onto the hemisphere $e\cdot v>0$
has surface Jacobian $(1+\norm t^2)^{-k/2}$ by differentiation.
Thus $v$ has density proportional to $(e\cdot v)_+$ on the sphere.
To find the probability that $v$ lies in the positive orthant,
let $V$ be uniform on the sphere and use sign symmetry to obtain
\[
 \Prob\{l_i\ge0\text{ for every }i\}
 =\frac{\E[(e\cdot V)\ind_{\{V\ge0\}}]}{\E[(e\cdot V)_+]}
 =\frac{2^{-k}\sqrt{k}\,\E|V_1|}{\E|V_1|/2}
 =2^{1-k}\sqrt k .
\]

\paragraph{Counting candidates.}
Let $N$ count the candidates. Given the selected rows, each
remaining row independently lies on the side containing the origin
with probability $\Phi(z)$. The foot condition is independent of the
distance, which has the law of $|G|/\sqrt{k}$ for a standard normal
$G$. Summing over the choices of rows gives
\[
 \E N=\binom Mk 2^{1-k}k\sqrt{\frac{2}{\pi}}\int_0^T
           e^{-kz^2/2}\Phi(z)^{M-k}\,\dd z .
\]

In the capacity proof, $C$ and $c$ denote positive absolute constants
whose values may change from line to line. The logarithmic derivative
of the integrand satisfies
$-kz+(M-k)\phi(z)/\Phi(z)\ge m q T/2$ on $[0,T]$ for all large
$m,T$, since $\phi(T)\ge pT$ and $q\to\infty$. Integrating back from
the endpoint bounds the integral by $2/(m q T)$ times the value
of the integrand there. With $\binom Mk\le(eM/k)^k$ and
$p=\phi(T)T^{-1}(1+O(1/R))$, the expectation is at most
\[
 \frac{C}{qT}
 (e qT\sqrt{\pi/2})^k
 \exp\{-mq+O(k/R+kp)\}.
\]
The endpoint estimate cancels the extra factor $qT$ from the power
$k=m+1$. The logarithm of the expectation divided by $m$ is thus at
most $-\Delta+O(1/m+1/R+p)$. For $\Delta\ge w$ the expectation
vanishes since $mw\ge\log m$. Markov's inequality and Wendel's
formula prove the upper bound.

\section{Choosing a direction and nearly tight rows}\label{choice}

Feasibility may depend on a region of very small area. We give more
weight to directions where the nearly tight rows leave little room
for rotation. To choose the weight we estimate the volume cut out
by the linearized constraints in the tangent space.

Let $\sigma_m$ denote uniform probability on $S^m$. We construct a
nonnegative random weight $H(u)$ supported on feasible directions.
Positivity of $V=\int H(u)\,\dd\sigma_m(u)$ then implies feasibility.

\begin{lemma}\label{plant}
There is an absolute $K_0$ such that along every sequence
$m,T\to\infty$ with $q-q_0\to0$ and $\Delta\le-K_0w$ we have
\[
 \E V=1-o(1),\qquad \E V^2\le\exp(m e^{-\alpha R})+o(1),
 \qquad \alpha=1/32 .
\]
\end{lemma}

No rate is required for $q-q_0$ to vanish. We may thus apply the
lemma at a reduced dimension and threshold whenever its hypotheses
still hold. We fix its constants before choosing $K$.

The construction below gives the first moment. Sections~\ref{near}
and~\ref{far} bound the second by splitting pairs according to their
angle. When $R$ is large compared with $\log m$, these bounds imply
$\Prob(\mathcal F)\to1$. Section~\ref{repair} treats the remaining case.

In the $m$-dimensional tangent space, at least $m+1$ one-sided
constraints are needed to bound a nonempty region. With exactly
$m+1$ normals in general position, there is one linear dependence
up to scale. The region is bounded precisely when the coefficients
can all be taken positive. Indeed, a positive dependence forces any
direction having nonpositive inner product with all the normals to
be orthogonal to each of them. The coefficients also enter the
volume formula \equationref{simplex}.

\paragraph{The selected rows.}
Fix $u$ and write $x_i=Y_i\cdot u$ for each row's score.
Let $G_i$ be the coordinates of its projection onto $u^\perp$
in an orthonormal frame. They are independent standard normals,
independent of $x_i$, and give the first variation of the score.
Choose a set $I$ of $k$ indices. Almost surely the $k\times m$ matrix
$G_I$ of their tangent coordinates has rank $m$.
We retain the set only if the line $\ker G_I^\top$ contains a strictly
positive vector $y$, which we normalize by $\norm y=\sqrt k$.
For fixed $u,I$ the line is uniform by orthogonal invariance. Of the
orthants, only two give the required signs, so the probability is
$2^{-m}$. Conditional on this event, $y$ has the law of
$\sqrt k (|Z_i|)_{i\in I}/\norm Z$ for a standard Gaussian vector
$Z\in\R^k$. The same invariance makes the line independent of the
volume factor $D_I=\sqrt{\det(G_I^\top G_I)}$.

These tests are measurable even without a continuous choice of frame.
The entries of $G_I G_I^\top$ are inner products of projected rows.
When the rank is $m$, dividing the adjugate by its trace gives the
orthogonal projection onto the kernel. We project the vector of ones,
check positivity and normalize. We discard sets of lower rank.

\paragraph{A truncation.}
To specify a narrow strip of scores below the threshold, set
$B=1/w$, $\delta=D/B^2$ and $U=T-B\delta h/T$, where $D$ now
denotes a large absolute constant fixed in Section~\ref{near}.
The two terms in $w$ ensure $hB^2\le1$ and $m/B\ge\log m$.
The first inequality controls the quadratic error in rotating a
direction. The second lets us absorb polynomial factors in $m$.

Truncating the scores to this strip introduces a normalizing factor
for each selected row. To control the product when some coordinates
are small, we impose the following test for an absolute constant $C_1$.
\begin{equation}\label{test}
 \sum_{i\in I}-\log(1-e^{-By_i})\le C_1 k/B .
\end{equation}
For sufficiently large $C_1$, this holds with probability
$1-o(1)$ conditional on positivity. On $\norm Z\le2\sqrt k$, the
left side is bounded by a sum of independent copies of $f(B|Z_1|/2)$,
where $f(t)=-\log(1-e^{-t})$. Since $f$ and $f^2$ are integrable
on $(0,\infty)$ and the Gaussian density is bounded, each term has
mean and variance $O(1/B)$. The claim follows from Chebyshev's
inequality, $k/B\ge\log m$ and Gaussian concentration of $\norm Z$.

\paragraph{The strip density.}
For a selected score $x$, let $t=T(T-x)/h$ be its rescaled gap
below the threshold. Give this row the weight
\begin{equation}\label{tilt}
 a_y(x)=\frac{T}{h\phi(x)}
 \frac{y e^{-yt/\delta}}{\delta(1-e^{-By})}
 \ind_{\{0<t<B\delta\}} ,
\end{equation}
where $y$ is the corresponding coordinate of the positive vector. This
restricts $x$ to $(U,T)$. The factor $1/\phi(x)$ cancels the normal
density and $y$ cancels an inverse coordinate in \equationref{simplex}.
Under the weighted standard normal law, $yt/\delta$ is exponential
of mean one conditioned to be below $By$. Thus
$\int a_y(x)\phi(x)\,\dd x=1$ for every $y>0$.
Unselected rows receive weight $\ind_{\{x\le U\}}/\Phi(U)$.

Write $\mathcal T_I$ for the event that the selected tangents pass
the rank, positivity and truncation tests. Define
\[
 H(u)=\frac{2^m}{\binom Mk}
 \sum_{|I|=k}\ind_{\mathcal T_I}
 \prod_{i\in I}a_{y_i}(x_i)
 \prod_{i\notin I}\frac{\ind_{\{x_i\le U\}}}{\Phi(U)} ,
\]
where we set a discarded summand equal to zero. At each direction
only one set can contribute, namely the indices with $x_i>U$.
Conditional on the tangents, the product of score weights in each
retained summand integrates to one. The prefactor compensates for
the number of sets and the probability of positivity. Since the
truncation test then succeeds with high probability,
$\E H(u)=1-o(1)$ and hence $\E V=1-o(1)$.

\section{Pairs of nearby directions}\label{near}

Consider the expected integral of $H(u)H(v)$ over pairs at angle
$\theta\le Bh/T$. By symmetry this is at most twice the contribution
from pairs with $0<H(v)\le H(u)$. We use one factor $H(u)$ as a
density on samples and directions, and bound the other weight by
$H(u)$ times the indicator of feasibility at $v$. The weight and
the volume of possible rotations then involve the same vector $y$.

With $\dd\mu=H(u)\,\dd\Prob\,\dd\sigma_m(u)$, the contribution of
nearby pairs is at most
\[
 2\int H(u)
    \int_{\theta(u,v)\le Bh/T}
      \ind_{\{v\ \mathrm{feasible}\}}\,\dd\sigma_m(v)\,\dd\mu .
\]
Almost everywhere under this finite measure there is a unique
contributing set $I$. Given $u$, $I$ and the selected rows, the other
rows are independent, each conditioned on $x_i\le U$. We first
average the feasibility indicator over these rows, then integrate
over the second direction, and finally average over the selected
rows. Nonnegativity justifies this order.

Write $t_i=T(T-x_i)/h$ for the selected gaps in rescaled units and
$S=\sum_{i\in I}y_i t_i/\delta$ for their weighted sum. The second
factor $H(u)$ is at most
\begin{equation}\label{height}
 \frac{2^m}{\binom Mk}\Phi(U)^{-(M-k)}
 \left(\frac{T}{h\delta\phi(T)}\right)^k
 e^{C_1 k/B-S}\prod_{i\in I}y_i
\end{equation}
by \equationref{test} and $\phi(x)\ge\phi(T)$ on the strip.

\paragraph{The simplex of possible rotations.}
Put $z=T\theta/h$. On an interval of rescaled angles with upper
endpoint $b\le B$, use tangent coordinates
\[
 v=\frac{u+(h/T)w'}{\sqrt{1+(h/T)^2\norm{w'}^2}},
 \qquad \norm{w'}\le2b .
\]
Indeed, $\norm{w'}=(T/h)\tan\theta\le 2z$ for these small angles.
Let $t$ denote the vector of selected gaps. Feasibility at $v$
requires
\[
 G_Iw'\le t+2hb^2\ind=:d_I ,
\]
by $\sqrt{1+x}\le1+x/2$, with $\ind$ denoting the all-ones vector.
The extra term bounds the effect of normalizing the direction.

Use the slacks as coordinates. The map $w'\mapsto d_I-G_Iw'$
multiplies $m$-volume by $D_I$. Since the column space is the
orthogonal complement of the positive vector, this map takes
the simplex $G_Iw'\le d_I$ onto the section of the positive orthant
by $y^\top x=y^\top d_I$. The volume in the orthant below level
$a>0$ of this linear functional is $a^k/(k!\prod y_i)$.
Differentiating and multiplying by $\norm y$ gives the section area.
By $\sum_i y_i\le k$ and the chart Jacobian
$(h/T)^m(1+(h/T)^2\norm{w'}^2)^{-k/2}$, the uniform spherical
measure of directions in the interval satisfying the selected
constraints is at most
\begin{equation}\label{simplex}
 \frac{(h/T)^m}{|S^m|}
 \frac{\sqrt k\,\delta^m}{m!\,D_I\prod_{i\in I} y_i}
 \left(S+\frac{2khb^2}{\delta}\right)^m ,
\end{equation}
where $|S^m|$ denotes surface area. The factor $y$ in \equationref{tilt}
cancels the reciprocal of each $y_i$ in the volume bound.
The product of \equationref{height} and \equationref{simplex} therefore depends
on the selected gaps only through $S$. For $l\ge0$ we use
\[
 \sup_{s\ge0}e^{-s}(s+l)^m\le(m/e)^m(1+e l/m)^m .
\]
The maximum occurs at $(m-l)_+$, and $e^x\le1+(e-1)x$ on $[0,1]$.
Since $hB^2\le1$, normalizing the direction increases the bound
$(m/e)^m$ by a factor at most $(1+4e b^2/D)^m$.

\paragraph{The other rows.}
The remaining rows offset this increase in volume. For
$4B\delta\le z\le B$,
a row conditioned on $x_i\le U$ has probability at least
$c_{\rm sep}phz$ of violating the constraint at a fixed direction
$v$ at that angle, for some absolute $c_{\rm sep}>0$.
Indeed $[T-\theta,T-\theta/2]\subset(-\infty,U]$ has probability at
least $\theta\phi(T)/2$. For a score in this interval the independent
standard normal coordinate along the rotation need only exceed
$(T-x_i\cos\theta)/\sin\theta\le3$, since $T\theta\le hB=o(1)$.
Thus the remaining $M-k$ rows all pass with probability at most
$e^{-c_0 mz}$ for an absolute $c_0>0$, using $A\to1$.
On each annulus we apply this probability bound before enlarging
the domain to the full simplex in \equationref{simplex} to estimate the
volume. This order requires no independence across directions.

On $z\le 4B\delta$ the extra volume factor is only
$\exp(O_D(m/B^2))$. For $a=2^j\,4B\delta<B$, $j\ge0$, consider
the intervals $[a,\min(2a,B)]$. They cover the remaining range,
and each upper endpoint is at most both $2a$ and $B$.
Since $c_0$ is independent of $D$, we may choose $D$ so large
that $4\sqrt{e/D}\le c_0/2$. The inequality $\log(1+x^2)\le x$
for $x\ge0$ then yields $\log(1+16e a^2/D)\le c_0 a/2$ for all
$a>0$. Thus the probability bound for the other rows offsets
the increase in volume on each of the $O_D(1+\log m)$ intervals.

\paragraph{Averaging the Jacobian.}
It remains to average $D_I^{-1}$ over the selected rows. Its
integral under the weighted measure is at most its unconditioned
expectation for a fixed set. Indeed, the score weights integrate to
one, the factor $2^m$ compensates for positivity, and $D_I$ is
independent of the kernel line. Orthogonalizing the successive
Gaussian columns gives independent lengths with chi laws of degrees
$k,k-1,\ldots,2$. Their product is $D_I$, so the inverse moments
telescope to give
\[
 \frac{\E D_I^{-1}}{|S^m|}
 =\frac{\Gamma((m+1)/2)}{2\pi^{(m+1)/2}}
 \prod_{j=2}^{m+1}\frac{\Gamma((j-1)/2)}{\sqrt2\,\Gamma(j/2)}
 =\frac{1}{2(2\pi)^{m/2}} .
\]
For the unselected rows, $-(M-k)\log\Phi(U)\le mq+O_D(m/B)$,
since $\tail(U)/p=1+O_D(h/B)$ by the Gaussian tail derivative and
$qp=o(1/B)$. Combining the bounds gives a contribution of at most
\[
 (1+\log m)e^{O_D(m/B)}
 \frac{2^m e^{mq}}{\binom Mk}
 \left(\frac{T}{h\delta\phi(T)}\right)^k
 \frac{(h/T)^m\sqrt k\,\delta^m}{(2\pi)^{m/2}m!}(m/e)^m .
\]
To identify the exponential rate, use
$\binom Mk^{-1}\le k! M^{-k}e^{O(k^2/M)}$ and
$T/(Mh\phi(T))\le1/(Am)$. Since $k=m+1$ and $A=hq$, the base of
the $m$th power is bounded up to a factor $e^{O_D(1/B)}$ by
$2e^q h/(\sqrt{2\pi}\,eTA)=e^{\Delta}$. The bound becomes
\[
 \frac{(1+\log m)k^{3/2}}{Am\delta}
 \exp\{m(\Delta+O_D(1/B))\}.
\]
The logarithm of the prefactor is $O_D(\log m)$, and
$m/B\ge\log m$. Thus for sufficiently large $K_0$ the negative
term in the exponent dominates both errors, and the contribution
of nearby pairs is $o(1)$.

\section{Pairs at larger angles}\label{far}
At larger angles we estimate the product of the weights directly.
A row selected twice contributes through the joint density of its
two scores on the strip. A row selected at neither direction
contributes through the probability that both scores fall below it.

\subsection*{Rows selected at both directions}

For $0<\theta<\pi$ put $\rho=\cos\theta$. The scores $X,X'$ of a
single row are standard normals of correlation $\rho$. Write
$f_\rho$ for their joint density and set
\[
 P_U(\theta)=\Prob(X\le U,\,X'\le U),\qquad
 C_U(\theta)=\frac{P_U(\theta)}{\Phi(U)^2},\qquad
 Q(\theta)=\sup_{U\le x,x'\le T}
           \frac{f_\rho(x,x')}{\phi(x)\phi(x')}.
\]
For all sufficiently large $m,T$, we claim that for some absolute
$C$ and uniformly in $0<\theta<\pi$,
\begin{equation}\label{capacity-pairs}
 \E[H(u)H(v)]\le C_U(\theta)^M
 \exp\left\{O(kp)+C B k\sqrt{\frac{k}{M}Q(\theta)}\right\}.
\end{equation}

Fix the sets $I,I'$ selected at $u,v$ respectively and write
$j=|I\cap I'|$. Rows outside the union contribute $C_U^{M-2k+j}$.
For the selected rows we retain only the positivity test among the
tangent tests. For each row selected just once, we also drop the
indicator at the opposite direction. Its normalizing factor remains,
giving $\Phi(U)^{-2(k-j)}$ in total. Both this factor and
$C_U^{-2k+j}$ are bounded by $\exp(O(kp))$ uniformly, since
$P_U\ge1-2\tail(U)$.

We first bound the weights on the shared rows uniformly in the
two null vectors. For $U<x<T$ we have
\[
 a_y(x)\le\frac{T(y+1/B)}{h\delta\phi(x)}
\]
by $e^{By}-1\ge By$. For $j\ge1$ the arithmetic-geometric mean
inequality and $\norm y=\sqrt k$ give
\[
 \prod_{i\in I\cap I'}(y_i+1/B)
 \le \big(\sqrt{k/j}+1/B\big)^j .
\]
Apply this bound at both directions, keeping the two strip
indicators on each shared row.

For rows selected just once we can integrate the score weights
exactly. Condition on the shared rows in full, the tangent
coordinates at $u$ of rows in $I\setminus I'$ and those at $v$
of rows in $I'\setminus I$. This determines positivity and, on that
event, both null vectors. The remaining scores are independent
standard normals because the families use disjoint rows and we
conditioned only on each such row's tangents at the selected
direction. Thus the product of their $a_y$ factors integrates to
one. The discarded indicators would also have depended on these
scores.

Condition now on the shared rows alone. Suppose $j<k$. At each
direction project the singly selected tangents onto the orthogonal
complement of the span of the $j$ shared tangents. Its dimension
is $m-j$ almost surely. Any positive dependence must still hold
after the shared tangents vanish under projection. The $k-j$
projected rows are independent standard Gaussians in dimension
$m-j$, so the probability of such a dependence is $2^{-(m-j)}$,
including in dimension zero. The two projected families are
conditionally independent. For $j=k$ we use the bound one.
In either case multiplication by $2^{2m}$ leaves a factor at most
$4^j$.

The two scores of each shared row now contribute at most
\[
 \left(\frac{T}{h\delta}\right)^2
 \int_U^T\!\int_U^T
 \frac{f_\rho(x,x')}{\phi(x)\phi(x')}\,\dd x\,\dd x'
 \le B^2 Q(\theta).
\]
Averaging over the choices of sets amounts to drawing two independent
uniform $k$-sets. The probability of overlap $j\ge1$ is at most
$\binom kj(k/M)^j\le(ek^2/(jM))^j$ by a union bound. After factoring
out $C_U^M\exp(O(kp))$, summing over the overlap gives at most
\[
 1+\sum_{j=1}^k(a/j^2)^j\le
 \sum_{j=0}^\infty\frac{a^j}{(j!)^2}\le e^{2\sqrt a},
 \qquad a=4e(B+1)^2 k^3 Q(\theta)/M .
\]
This proves \equationref{capacity-pairs}.

\subsection*{Integrating the overlap estimate}

For two independent uniform directions the angle $\theta$ has
density $c_m\sin^{m-1}\theta$ on $(0,\pi)$, with
$c_m=\Gamma((m+1)/2)/(\sqrt\pi\,\Gamma(m/2))=O(\sqrt m)$.
We first estimate the density ratio on the strip. For $0\le\rho<1$,
diagonalizing the joint density along the sum and difference of
the scores gives
\[
 Q(\theta)\le\frac{e^{R\rho/(1+\rho)}}{\sin\theta}
 \le\frac{C}{p T\sin\theta}\exp\{-R\tan^2(\theta/2)/2\}.
\]
For $\rho=-r$ with $0<r<1$, the exponent in the density ratio
at $x,x'\ge U>0$ satisfies
\[
 \frac{-r^2(x^2+(x')^2)-2rxx'}{2(1-r^2)}
 \le -\frac{rU^2}{1-r}.
\]
Since $-\log(1-r^2)\le-\log(1-r)\le r/(1-r)$, this negative exponent
also absorbs the prefactor $(1-r^2)^{-1/2}$ for large $T$.
Thus $Q(\theta)\le1$ throughout the negative correlation range.

For the rows selected at neither direction, the excess over the
independent probability is bounded by the probability that both
scores exceed the cutoff. Bounding that event by a tail event for
the sum gives
\begin{equation}\label{sum}
 \log C_U(\theta)
 \le\frac{\tail(U/\cos(\theta/2))}{\Phi(U)^2}
 \le C p\exp\{-U^2\tan^2(\theta/2)/2\}.
\end{equation}
The last inequality follows by translating both tail integrals to
the positive half-line and comparing their integrands. Near zero
we need to know how quickly the joint probability decreases with
the angle. Differentiating the bivariate normal probability with
respect to the correlation~\cite{plackett} yields
\[
 \frac{\dd}{\dd\theta}\log C_U(\theta)
 =-\frac{\exp\{-U^2/(1+\cos\theta)\}}{2\pi P_U(\theta)}.
\]
In particular this derivative is at most $-c p T$ for
$0<\theta\le1/T$, for some absolute $c>0$, and remains negative thereafter.

\paragraph{From $Bh/T$ to $B_0/T$, where $B_0=\sqrt{48\log R}$.}
Return to the variable $z=T\theta/h$. The density of $z$ is at
most $c_m(h/T)^m z^{m-1}$. In \equationref{capacity-pairs} the shared
rows contribute at most $C B/\sqrt z$ to the logarithm divided by
$m$, since $k/M=O(hp)$ and $\sin\theta\ge\theta/2$.
Integrate the derivative bound starting from
$\log C_U(0)=-\log\Phi(U)$. By $q-\log(T/h)=O(1)$, the leading
term at zero cancels the contribution of the angular scale factor.
The logarithm of the full integrand divided by $m$ is then at most
\[
 C+\log z-c_2\min(z,1/h)+C B/\sqrt z
\]
for some absolute $c_2>0$. On $B\le z\le1/h$ we have
$B/z^{3/2}\le B^{-1/2}=o(1)$, so the bound is at most $-c_2 z/2$
eventually. On $1/h\le z\le B_0/h$ the last term is bounded
and $\log(B_0/h)=o(1/h)$. The two integrals together are at most
\[
 \frac{2}{c_2m}e^{-c_2mB/2}+\frac{B_0}{h}e^{-c_2m/(2h)}=o(1).
\]

\paragraph{From $B_0/T$ to $\pi/3$.}
Here the spherical measure alone decays exponentially in the
dimension. Since $U^2=R-O_D(h/B)$, the exponent in \equationref{sum}
is at most $-6\log R+o(1)$. Thus $\log C_U\le CpR^{-5}$ and
$Q\le CR^{-6}/p$. The logarithm of the bound in
\equationref{capacity-pairs} divided by $m$ is
$O(qR^{-5}+p+B\sqrt h R^{-3})=o(1)$, so the integral still decays
exponentially in $m$.

\paragraph{From $\pi/3$ to $\pi$.}
This range contains almost all pairs. Since $\tan^2(\theta/2)\ge1/3$,
we have $\log C_U\le Cp e^{-R/8}$ and $Q\le C(1+e^{-R/8}/p)$,
where the latter estimate also uses the negative correlation bound.
As $B\sqrt h\le1$, the right side of \equationref{capacity-pairs} is at most
$\exp(m e^{-R/32})$ for all large $T$. Together with the three
vanishing contributions, this proves Lemma~\ref{plant}.

\section{Turning a small chance of success into high probability}\label{repair}

Under the hypotheses of Lemma~\ref{plant}, Cauchy--Schwarz gives
\begin{equation}\label{chance}
 \Prob(\mathcal F)\ge\Prob(V>0)\ge
 \frac{(\E V)^2}{\E V^2}\ge\exp(-m e^{-\alpha R}-o(1)).
\end{equation}
If $R\ge2\log m/\alpha$, the bound tends to one.
Otherwise the bound in \equationref{chance} may tend to zero. Even then,
Gaussian concentration controls the typical \emph{distance} from
feasibility, measured by the norm of the violations.
We start at a slightly lower threshold and reserve independent blocks
of coordinates to correct the largest violations. The gap between
thresholds leaves room for the random changes in the other scores.

\paragraph{The initial direction.}
Fix $0<\beta<\alpha/20$. We lower the threshold by $t=h^{3/2}/T$
and take the number of corrections $n$ to be the least positive
integer with $2^n\beta R\ge4\log m$. Reserve $n$ disjoint blocks of
\[
 d_j=\lceil m e^{-\beta R/2}2^{-j-1}\rceil,\qquad 0\le j<n ,
\]
columns, leaving $m'+1$ columns for the initial direction.
Here $2^n=O(\log m/R)$, $\sum_j d_j=O(m e^{-\beta R/2})$, and
$\min_j d_j\ge m^{0.9}$ eventually. Indeed, the smallest block has
size at least a constant times $m^{1-\beta/\alpha}R/\log m$.

We check that the moment estimates still apply to the matrix $X$
of unreserved columns at threshold $T'=T-t$.
Its load $q'=M\tail(T')/m'$ differs from $q$ by $O(\sqrt h)$
because $\tail(T')/p=1+O(h^{3/2})$ and $q e^{-\beta R/2}=o(\sqrt h)$.
Write primes on the parameters computed at this reduced dimension
and threshold. Since $q_0(T')-q_0(T)=O(h^{3/2}/R)$, we have
$q'=q_0(T')+o(1)$, $\Delta'=\Delta+O(\sqrt h)$ and $w'/w\to1$.
The implied constants are independent of fixed $K$ once $hq\le2$.
Thus for sufficiently large $K$, $q=q_0-Kw+O(p/m)$ implies
$\Delta'\le-K_0 w'$.

Measure the residual by the Euclidean norm of the positive parts
of the score excesses. The minimum residual
\[
 D(X)=\min_{\norm u=1}\norm{(Xu-T'\ind)_+}
\]
is $1$-Lipschitz in Frobenius norm. Indeed the positive-part map is
nonexpansive and $\norm{(X-X')u}\le\norm{X-X'}_{\rm F}$ for every
unit $u$. Put $s_m=\sqrt{m e^{-\beta R}}$. Gaussian
concentration~\cite[Theorem 2.26]{wainwright} bounds the probability
of a zero residual in terms of its mean. Combining this with
\equationref{chance} at $(m',T')$ gives
\[
 e^{-m'e^{-\alpha (T')^2}-o(1)}
 \le \Prob\{D(X)=0\}\le e^{-(\E D(X))^2/2}.
\]
Here $s_m^2\ge m^{1-2\beta/\alpha}\to\infty$ and
$(T')^2=R+o(1)$, so $\E D(X)=o(s_m)$. The opposite tail gives
$\Prob\{D(X)>s_m/2\}\le e^{-s_m^2/32}$ eventually.
To choose the initial direction measurably, take the first unit
vector in a fixed countable dense sequence with residual at most
$D(X)+1$. With probability tending to one its score vector $S_0$
satisfies $\norm{(S_0-T'\ind)_+}^2\le m e^{-\beta R}$.

\paragraph{One correction.}
At each step we double the exponent $x_j=2^j\beta R$ in the residual
bound and halve the distance of $\tau_j=T-t2^{-j}$ from the final
threshold. Set $g_j=(\tau_{j+1}-\tau_j)/2=t2^{-j-2}$. Suppose
$\norm{(S_j-\tau_j\ind)_+}^2\le m e^{-x_j}$.
We correct the set $J_j$ of rows with scores above $\tau_j+g_j$.
Each contributes at least the square of the half-increment, so
\[
 |J_j|\le m e^{-x_j}/g_j^2,\qquad
 |J_j|/d_j\le C t^{-2}2^{3j}e^{-x_j+\beta R/2}=o(1)
\]
uniformly, since $\log(Ct^{-2}2^{3j})=O(\log R+j)=o(x_j)$.

A finite set is an $\varepsilon$-net of the unit sphere if each
point of the sphere lies within distance $\varepsilon$ of a point
of the set. In dimension $s$ one can take at most
$(1+2/\varepsilon)^s$ points. A bound on a linear map at these
points gives an operator norm bound at the cost of a factor
$(1-\varepsilon)^{-1}$ for $0<\varepsilon<1$~\cite[Lemmas~5.2--5.3]{vershynin}.

Given the past, the new block on these rows is a
$|J_j|\times d_j$ matrix $Z_j$ of independent standard normals.
When the set is nonempty, except with probability $e^{-c_3 d_j}$
for some absolute $c_3>0$, it has full row rank and least singular
value at least $\sqrt{d_j}/2$. Indeed, apply chi-squared tail bounds
on a $1/8$-net of the unit sphere of $\R^{|J_j|}$ of size at most
$17^{|J_j|}$. On this net all lengths $\norm{Z_j^\top v}$ lie
between $3\sqrt{d_j}/4$ and $5\sqrt{d_j}/4$ except with this probability.
The operator norm is then at most $10\sqrt{d_j}/7$, so the lower
bound on the whole sphere is $4\sqrt{d_j}/7$.

Choose the minimum norm solution of
$Z_j w_j=-(S_j-\tau_j\ind)_{J_j}$, or zero for an empty set.
The singular value bound gives
\[
 \norm{w_j}^2\le4m e^{-x_j}/d_j\le C2^j e^{-x_j+\beta R/2}.
\]
Append these coordinates to the current vector without normalizing,
and call the new scores $S_{j+1}$. On $J_j$ they equal $\tau_j$.
Elsewhere, conditional on the past and $Z_j$, the changes are
independent centered normals with variance $\norm{w_j}^2$.
Before the correction these rows were below $\tau_{j+1}$ by at
least $g_j$. For a nonzero correction the squared gap in units of
this variance satisfies $g_j^2/\norm{w_j}^2\ge e^{x_j/3}$ uniformly
in $j$ for all large dimensions, by the same estimate used for
$|J_j|/d_j$. Hence the conditional expected squared residual above
$\tau_{j+1}$ is at most
\[
 C M\norm{w_j}^2\exp\{-g_j^2/(4\norm{w_j}^2)\}\le m e^{-4x_j}.
\]
Indeed, for $Z\sim N(0,1)$, $\sigma>0$ and $g>0$,
\[
 \E(\sigma Z-g)_+^2
 \le \sigma^2(\E Z^4)^{1/2}\Prob(Z>g/\sigma)^{1/2}
 \le \sqrt3\,\sigma^2 e^{-g^2/(4\sigma^2)}.
\]
Since $M/m\le e^R$, $\norm{w_j}^2\le1$ eventually and
$R\le x_j/\beta$, the bound follows from
$\sqrt3\exp(x_j/\beta-e^{x_j/3}/4)\le e^{-4x_j}$
uniformly for $x_j\ge\beta R\to\infty$. A zero correction gives
zero residual. Conditional on the singular value bound, Markov's
inequality now bounds the probability that the induction hypothesis
fails at step $j+1$ by $e^{-2x_j}$.

\paragraph{Conclusion.}
Given a successful initial choice, the sum of the failure
probabilities over the corrections is at most
$n e^{-c_3 m^{0.9}}+e^{-2\beta R}/(1-e^{-2\beta R})=o(1)$.
After $n$ corrections the residual norm is at most $m^{-3/2}$,
smaller than $t2^{-n}$ since $R=O(\log m)$ and $2^n=O(\log m)$.
Every score is therefore at most $T$. Normalizing the concatenated
vector, whose norm is at least one, preserves this bound since $T>0$.
This proves Theorem~\ref{capacity}.

\section{The distribution of the last feasible load}\label{sec:microfacet}

The upper bound uses the expected number of candidate facets. The
law of the last feasible load depends on the probability that there
is at least one. The difference matters when several contacts occur
in the same region of feasible directions. Write $h_M(u)=\max_{i\le M}Y_i\cdot u$.
The support function $h_M$ may have two local minima on a single
feasible arc, as in \figref{fig:contacts}.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.90\linewidth]{contacts.pdf}
 \caption{Two contacts in one feasible arc. Each thin curve shows
 the score of one row as a unit vector rotates in the plane.
 The blue curve is their maximum $h_M$. The two marked minima
 lie below $T$, and so does every point between them.}
 \label{fig:contacts}
\end{figure}

Recall the candidates of Section~\ref{facet-upper}. Let $N$ count
unordered sets of $k$ affinely independent rows satisfying the
following conditions. Their affine span is a hyperplane $y\cdot u=z$
with $\norm u=1$ and $0<z\le T$. The foot
$zu$ lies in their convex hull, and every remaining row satisfies
$y\cdot u<z$. An extra equality has probability zero by general
position. We take $N=0$ if fewer than $k$ rows are present.
When the convex hull of all rows contains the origin in its interior,
these sets give exactly the supporting facets counted in
Section~\ref{facet-upper}, almost surely. On this event feasibility is
equivalent to $N>0$.

We center the load where the expected count tends to one. Its
exponential rate determines the leading term of the center, while
the prefactor contributes a logarithmic correction.
Put $L=\log T$, $c_*=1+\tfrac12\log(\pi/2)$ and define
\[
 \Psi_T(r)=\log\left(\sqrt{\pi/2}\,\frac{r\phi(T)}p\right)
       +\left(\frac rp-1\right)\log\frac{1-p}{1-p/r},
 \qquad \ell_m=\tfrac12\log(\pi m/2).
\]
For the asymptotic estimates we may take $T\ge 2$. Let $r_T$ be the
unique root of $\Psi_T(r)=0$ on $r>1$. Write the magnitude
of the slope there and the resulting center as
\[
 s_T=-\Psi_T'(r_T),\qquad b_{m,T}=m r_T-\ell_m/s_T.
\]

\begin{theorem}\label{thm:microfacet}
As $m,T\to\infty$ at arbitrary relative rates, along every sequence with $q/L\to1$,
\[
 \E N=(1+o(1))\sqrt{\frac{2}{\pi m}}\,e^{m\Psi_T(q)}.
\]
Here $s_T=1+O(1/L)$ and
\[
 r_T=L+\log L+c_*+\frac{\log L+c_*}{L}
            +O\left(\frac{(\log L)^2}{L^2}\right).
\]
If $Mp=b_{m,T}+x+o(1)$ for fixed $x\in\R$, then $\E N\to e^{-x}$
and $\limsup\Prob(\mathcal F)\le\min(1,e^{-x})$.
If in addition $m=o(\log T)$, then
\[
 \Prob(\mathcal F)\ \longrightarrow\ 1-\exp(-e^{-x}),
 \qquad
 \Prob\{pM_*-b_{m,T}\le x\}\ \longrightarrow\ \exp(-e^{-x}).
\]
Under the same condition $m=o(\log T)$ and at this load, let $\rho_M=\min_{u\in S^m}\max_{i\le M}Y_i\cdot u$.
For every fixed $y\in\R$,
\[
 \Prob\{m q T(T-\rho_M)< y\}\ \longrightarrow\
                 \exp\big(-e^{-(x+y)}\big).
\]
\end{theorem}

We shall derive the probability of a zero count by inserting a
candidate into a Poisson sample. The difficulty is to show that
insertion leaves the rest of the count unchanged with high probability.
A second contact near the first can occur only in directions close
to the span of the normals to faces near the foot. The same geometry
also gives the converse. A single rotation toward one such face can
show that the candidate is not the nearest facet.

\paragraph{The endpoint integral.}
For deterministic $M$, the main contribution to the expected count
comes from heights just below the threshold. To see how close they
are, let $f(z)=e^{-kz^2/2}\Phi(z)^{M-k}$. For $q\sim L$
the logarithmic derivative of this integrand at $T$ is asymptotic to
$mqT$. It decreases on $[0,T]$ and is $(1+o(1))mqT$ uniformly on
$[T-A/(mqT),T]$ for every fixed $A$. With the change of variable
$y=mqT(T-z)$, the ratio $f(z)/f(T)$ thus tends to $e^{-y}$ and is
bounded by $e^{-y/2}$. The integral of $f$ is asymptotic to $f(T)/(mqT)$.
Moving the upper endpoint down to $T-a/(mqT)$ for fixed $a>0$
multiplies this asymptotic by $e^{-a}$. Thus the rescaled depth has
an exponential limit under the normalized expected counting measure.

In the exact facet formula use $k\binom Mk=(M-m)\binom Mm$ and
$(M-m)\phi(T)/\Phi(T)\sim mqT$. The expectation becomes
\[
 (2+o(1))\binom Mm
       \left(\frac{e^{-T^2/2}}2\right)^m\Phi(T)^{M-m}.
\]
Stirling's formula gives the stated intensity. Keeping the full
binomial entropy in $\Psi_T$ allows arbitrary relative growth of the
dimension and threshold. Differentiating, we obtain
\[
 \Psi_T'(r)=p^{-1}\log\frac{1-p}{1-p/r},\qquad
 \Psi_T''(r)=-\frac1{r(r-p)}.
\]
Thus $\Psi_T$ is strictly decreasing for $r>1$. Its value at one is
positive for large $T$, and it tends to $-\infty$ at infinity.
For $r\sim L$, the normal tail estimate gives
$\Psi_T(r)=L+\log r+c_*-r+O(T^{-2}+rp)$.
Substitution and the derivative bound give the expansion of $r_T$.
Expanding the logarithms in $\Psi_T'$ then yields
$s_T=1-1/r_T+O(p)=1+O(1/L)$.
At the stated centering, Taylor expansion about $r_T$ gives
$m\Psi_T(q)=\ell_m-x+o(1)$, so the logarithmic correction cancels
the prefactor. Markov's inequality and Wendel's formula give the
one-sided estimate.
For the remainder of this proof assume $m=o(L)$.

\paragraph{Poisson sampling and the law seen from a facet.}
Let the number of rows have a Poisson law with mean $\lambda$ such
that $\lambda p=b_{m,T}+x+o(1)$. In this proof put $q=\lambda p/m$.
For the height cutoff and the bound on row lengths we use
\[
 a=\frac1{m\sqrt{mq}},\qquad z_0=T-\frac{a}{2T},\qquad
 B=\sqrt{32m q}.
\]
The choices give $m^2a\to0$, $mqa\to\infty$, and $B/T\to0$.
Let $Z$ count candidates with height in $[z_0,T]$. Summing the
Poisson series replaces $\binom Mk\Phi(z)^{M-k}$ in the facet
integral by $\lambda^k e^{-\lambda\tail(z)}/k!$. The logarithmic
derivative of the integrand is now $-kz+\lambda\phi(z)$, so the
same endpoint estimate applies. The exponential bound on the
integrand shows that heights below $z_0$ contribute a negligible
fraction of the expectation since $mqa\to\infty$. Hence
\[
 \mu:=\E Z
 \sim \sqrt{\frac2{\pi m}}\,
 \exp\left[m\left(1+\log\left(\sqrt{\pi/2}\,\frac{q\phi(T)}p\right)-q\right)\right]
 \longrightarrow e^{-x}.
\]
Indeed the exponent differs from $m\Psi_T(q)$ by $O(mqp)=o(1)$.

To see the sample from a typical counted facet, weight each
realization by its count and distinguish one of its candidates
uniformly. We can construct the resulting law from the original
Poisson sample. Independently draw an ordered set of $k$ rows from
the product Gaussian law weighted by
\[
 \ind_{\{\text{foot in simplex},\ z_0\le z\le T\}}\,
 e^{-\lambda\tail(z)}
\]
and normalized to a probability measure. Let $u$ be the unit normal
pointing toward the foot $zu$. Delete all rows of the original
Poisson sample whose projection on $u$ exceeds $z$, then insert
the distinguished rows. The new count $Z^s$ has the size-biased
law of the original count. For every bounded function $g$ on the
nonnegative integers,
\[
 \E[Zg(Z)]=\mu\,\E[g(Z^s)].
\]
This form of the multivariate Mecke identity~\cite[Theorem 4.4]{lp}
follows by summing over the distinguished $k$-set in the Poisson
series. The remaining rows form an independent Poisson sample of the
same mean. The probability that none lies beyond the distinguished
plane is $e^{-\lambda\tail(z)}$. Conditional on this event the sample
has exactly the law obtained by deletion.

The inserted simplex is a candidate almost surely. We prove that
$\Prob(Z^s=Z+1)\to1$. Close to $u$ the simplex itself restricts
the directions of a second contact. Farther away, the retained rows
exclude all feasible directions. Beyond a small cap the insertion
and deletion leave every candidate in the chosen height interval
unchanged.

\paragraph{The geometry of the inserted simplex.}
The plane of a face is the zero set of the corresponding barycentric
coordinate. In the notation
$D,U,t,e$ of Section~\ref{facet-upper}, the foot has barycentric
coordinates $l=(e-Ut)/\sqrt k$. After a tangent displacement $w$
these become $l+U(DD^\top)^{-1}Dw$. Dividing each initial coordinate
by the norm of its gradient gives the distance to the plane of the
opposite face,
\[
 d_i=l_i\left[(U(DD^\top)^{-1}U^\top)_{ii}\right]^{-1/2}.
\]
Conditional on $t$, the density calculation above gives
$D=(I+tt^\top)^{-1/2}D'$ with $D'$ a standard Gaussian matrix tilted
by $\det(D'D'^\top)^{1/2}$. The tilt comes from the factor
$\det(DD^\top)^{1/2}$ in the density of $t$ given the original matrix.
By rotational
invariance in the row index, for any fixed unit vector $v$,
$(v^\top(D'D'^\top)^{-1}v)^{-1/2}$ has the $\chi_3$ law.
To see this, take the first coordinate vector. The quantity is then
the distance of the first row from the span of the others. The volume
tilt multiplies its original $\chi_2$ density by the distance itself,
up to normalization. Thus, conditional on $t$, each $d_i$ has marginal law
\[
 \frac{l_i H}{\sqrt{1-2l_i+k l_i^2}},\qquad H\sim\chi_3.
\]
Conditional on $l_i>0$ for every $i$, the law of $l$ is that of
$(|G_i|/\sum_j|G_j|)_i$ for independent standard normals, tilted
by $\sum_i|G_i|/(\sqrt k\norm G)$. The tilt is at most one with mean
bounded away from zero.

\paragraph{How many faces are close to the foot?}
At each angular scale we shall approximate the possible directions
of a second contact by the span of the normals to nearby faces.
To control the dimension of this span at all scales, we prove
\begin{equation}\label{facecount}
 J_m=\sup_{y>0}\frac{\#\{i:d_i\le y\}}{k^2y}=O_{\Prob}(1).
\end{equation}
The face distances depend on the same random matrix. We isolate
this dependence before estimating the number of short distances.

Put $S=(D'D'^\top)^{-1/2}$, $X_i=\norm{S U^\top e_i}$ and
$Y=\norm{St}/\norm t$, with $Y=0$ at $t=0$. Here $e_i$ denotes a
coordinate vector in $\R^k$. The matrix $S$ is independent of $l$,
and the inverse chi law above gives $\E X_i\le C$ and $\E Y\le C$.
Since
\[
 (I+tt^\top)^{1/2}=I+\frac{tt^\top}{1+\sqrt{1+\norm t^2}},
 \qquad Ut=e-\sqrt k\,l,
\]
the distance formula gives
\[
 \frac{l_i}{d_i}
 =\norm{S(I+tt^\top)^{1/2}U^\top e_i}
 \le X_i+(k^{-1/2}+\sqrt k\,l_i)Y .
\]
For the moment use the representation of $l$ by independent absolute
normals without the tilt. Restoring the tilt multiplies probabilities
by at most an absolute constant. Given any prescribed error probability,
choose $A$ large enough that the bounds
\[
 Y\le A,\qquad \sum_i X_i\le Ak,\qquad \sum_i|G_i|\le Ak
\]
hold simultaneously except with the prescribed error probability.
On their intersection, $d_i\le y\le1/(2A\sqrt k)$ implies
$|G_i|\le2Ak y(X_i+A/\sqrt k)$.

Condition only on $S$, with $\sum_i X_i\le Ak$. Under this
conditioning the last inequalities for the $G_i$ are independent
events. The sum of their probabilities is at most $C_A k^2y$ by
boundedness of the normal density. For each $j=1,\ldots,k$ set
$y=j/(D_0 k^2)$ with $D_0\ge2A$. The probability that at least $j$
inequalities hold is at most $(e C_A/D_0)^j$ by a union bound over
$j$-sets. Summing over $j$ and taking $D_0$ large proves
\equationref{facecount}, since $J_m>D_0$ implies $d_{(j)}<j/(D_0 k^2)$
for at least one order statistic $d_{(j)}$.
In particular $\min_i d_i>a$ with high probability as $k^2a\to0$.

\paragraph{Possible directions of a second contact.}
Each supporting plane must leave the other candidate on the side
containing the origin. To express this restriction in the tangent
space, translate the inserted simplex by $-zu$ and call the result
$K$. Write $b_i$ for the outward unit normal to the face at distance
$d_i$ from zero. Suppose a second candidate has unit normal
$v=u\cos\theta+w\sin\theta$ with $w$ a unit tangent vector.
If its height is $z'$ and $0<T\theta\le1$, then
\[
 z\cos\theta+\sin\theta\max_{g\in K}g\cdot w\le z',
 \qquad z'\cos\theta\le z .
\]
The first inequality tests the vertices of the inserted simplex
against the second supporting plane. The second tests the foot of
the other candidate against the first plane. Combining them gives
$\max_{g\in K}g\cdot w\le z'\sin\theta\le T\theta$.
This rules out $T\theta\le a$ when $K$ contains the ball of radius $a$,
since $\sin\theta<\theta$. For $d\le T\theta\le2d$ we obtain
\begin{equation}\label{polar-cap}
 w\in 2dK^\circ=\operatorname{conv}\{2d b_i/d_i:1\le i\le k\}.
\end{equation}
Here $K^\circ=\{x:\max_{g\in K}g\cdot x\le1\}$ is the polar body.
To verify the identity, take the polar of the convex hull on the
right. Its defining inequalities are precisely the face inequalities
of $K$ after rescaling. Since this polar is bounded, the convex hull
contains zero in its interior, and taking the polar twice recovers it.
The faces closest to the foot give the polar vertices farthest
from zero.

\paragraph{Excluding a second contact at intermediate angles.}
A row whose score falls just short of the threshold can exceed it
after a small rotation. For each dyadic $d=2^j a\le1$, $j\ge0$,
consider the original rows with projection on $u$ in
$[T-2d/T,T-d/T]$. These rows survive deletion. Their number $n$ is
Poisson with mean at least $m q d$, and their tangent components
form an $n\times m$ standard Gaussian matrix $A_d$.
For $d\le T\theta\le2d$, any coordinate of $A_dw$ above $8$ would
give a score above $T$, since
\[
 \frac{T-(T-2d/T)\cos\theta}{\sin\theta}\le4+4d\le8 .
\]
It suffices to rule out directions in \equationref{polar-cap} for which
every coordinate is at most $8$.

Fix $J$ and condition on an inserted simplex with $J_m\le J$. With
probability tending to one we have $n\ge mqd/2$ at every scale,
by the Poisson lower tail bound and $mqa\to\infty$.
Fix a large constant $H$ common to all scales. Split the convex
combination in \equationref{polar-cap} into $w=w_0+w_1$, using vertices
with $d_i\le Hd$ for $w_0$ and all others for $w_1$. Then
\[
 w_0\in E_d=\operatorname{span}\{b_i:d_i\le Hd\},\quad
 \dim E_d\le Jk^2Hd=o(n),\quad
 \norm{w_1}\le2/H .
\]
The dimension estimate uses $m/q\to0$. On a net in the span $E_d$
we shall find many coordinates that exceed the cutoff by a fixed
amount. The remaining vertices have too little influence to bring all
these coordinates below the cutoff.

Let $f(s)=\min(1,(s-9)_+)$ and $\eta=\E f(G)>0$ for a standard
normal $G$. On the unit sphere of $E_d$, the empirical
average of $f$ over the $n$ projections is at least $\eta/4$
except with probability at most $C\exp(C\dim E_d-cn)$, conditional
on the simplex and $n$. Indeed the operator norm of the restricted
matrix is at most $4\sqrt n$ with this error by chi-squared tails
on a $1/2$-net. The empirical average is then $4$-Lipschitz.
At each point of an $\eta/16$-net, the average is over independent
variables in $[0,1]$. Hoeffding's inequality~\cite{hoeffding} bounds
the chance that this average falls below $\eta/2$. The Lipschitz
bound then costs at most $\eta/4$ between net points.
Since $\norm{w_0}\ge1-2/H$, for $H\ge 40$ at least $\eta n/4$ of
the entries of $A_dw_0$ exceed $8+1/2$. If $E_d$ is zero-dimensional,
no such $w$ exists.

To bound the projections of $w_1$ we can work one vertex at a time.
Set $\epsilon=\sqrt\eta/8$. For $d_i>Hd$, $\norm{A_d b_i}$ has the
$\chi_n$ law. For $H$ sufficiently large depending on $\epsilon$,
a union bound over
$2^rHd<d_i\le2^{r+1}Hd$, $r\ge0$, gives
\[
 \Prob\left\{\max_{d_i>Hd}\frac{2d\norm{A_d b_i}}{d_i\sqrt n}
                  >\epsilon\ \middle|\ K,n\right\}
 \le \sum_{r\ge0}J k^2 2^{r+1}Hd\exp(-c_\epsilon n4^rH^2).
\]
Outside this event $\norm{A_dw_1}\le\epsilon\sqrt n$ by convexity.
Keeping every entry of $A_dw$ at most $8$ would require
$\norm{A_dw_1}\ge\sqrt{\eta n}/4$, a contradiction.
Since $k^2d=O(n)$ and $n\ge mqa\,2^j/2$, the errors sum to $o(1)$
over all scales. Finally let $J$ grow in \equationref{facecount}. This
excludes other candidates throughout $0<T\theta\le1$.

\paragraph{Localization and the last angular range.}
A bound on row lengths limits how far a direction can turn while
keeping the score of a given row near the threshold. With probability
$1-o(1)$ all original and inserted rows have squared norm at most
$T^2+B^2$. For the original sample, the exponential
moment of $\chi_k^2$ at $(1-T^{-2})/2$ gives the upper bound
\[
 \lambda T^k \exp\left(-\tfrac12(1-T^{-2})(T^2+B^2)\right)=o(1)
\]
on the expected number of exceptions. For the inserted rows,
before conditioning on the foot lying in the simplex, the sum of
squared tangent lengths is
$\norm{D}_F^2+\norm{g-(g\cdot u)u}^2\sim\chi^2_{mk+m}$,
independently of $z$. Here $\norm{D}_F$ denotes the Frobenius norm.
Conditioning on positive barycentric coordinates increases the tail
bound by at most a factor $2^m$. Since $B^2/m^2\to\infty$, the bound
still tends to zero.

For $1\le T\theta\le 4B$, take an angular net of radius $1/(8BT)$
with centers in this region and cardinality at most $(C B^2)^k$,
by Euclidean packing. At a fixed center $v$ a Gaussian row has
probability at least $cp$ of satisfying
\[
 T+1/T\le Y\cdot v\le T+2/T,\qquad Y\cdot u\le z .
\]
The first interval has mass at least $cp$. Given the first score,
the second is normal with standard deviation $\sin\theta$ and
mean at most $T+2/T$, where $\sin\theta\ge1/(2T)$. Such a row
survives deletion. Under the norm bound its tangent length at $v$
is at most $B$, so its score exceeds $T$ throughout the net ball.
The probability that some center lacks such a row is at most
$(C B^2)^k e^{-cmq}=o(1)$ since $\log B=o(q)$.

Under the norm bound, a row that scores at least $z_0$ in a given
direction makes an angle of at most $2B/T$ with it. All inserted or
deleted rows reach this score at $u$. Outside the cap of angular
radius $4B/T$ they can therefore neither support nor obstruct a
counted facet. The two counts agree there.

Inside the cap the original sample has no counted facet with
probability $1-o(1)$. Indeed, it is independent of $u$, so by
rotational invariance the expected count in the cap is the bounded
quantity $\mu$ times the vanishing fraction of sphere area covered
by the cap. In the modified sample the distinguished candidate is
the only one there with probability $1-o(1)$, by the preceding
exclusions and general position. This proves the coupling.

\paragraph{Returning to the feasible load.}
The size-bias identity relates the derivative of the generating
function to the modified count. For $F(t)=\E t^Z$, $0<t<1$, the
coupling therefore gives
$|F'(t)-\mu F(t)|\le\mu\Prob(Z^s\ne Z+1)=o(1)$ uniformly.
Integrating with $F(1)=1$ gives the limiting probability of a zero
count, $F(0)\to\exp(-e^{-x})$. The expected number of candidates
below $z_0$ vanishes. By Wendel's formula conditional on the sample
size, the hull contains the origin in its interior with high
probability. This proves the feasibility limit for Poisson sampling.

For fixed $M$, monotonicity and Poisson concentration bound the
feasibility probability between those for means $M\pm M^{2/3}$,
up to $o(1)$. Both means give the same centering since
$pM^{2/3}=o(1)$ in this regime. Finally $M_*<M$ is exactly
infeasibility at $M$. Rounding costs at most $p$.

For $m=O(L)$ the expansion of $r_T$ and $s_T=1+O(1/L)$ give
\begin{equation}\label{explicit-center}
 b_{m,T}=m q_0+\frac{m(\log L+c_*)}{L}-\ell_m+o(1).
\end{equation}
Indeed $m(\log L)^2/L^2+(\log m)/L=o(1)$. The correction
$m(\log L+c_*)/L$ can matter even when $m/L\to0$. For instance,
it tends to one if $m=\lfloor L/\log L\rfloor$.

To obtain the radius law, return to $m=o(L)$ and vary the threshold
while keeping the sample size fixed. Apply the feasibility limit with
$T'=T-y/(m q T)$. Then $M\tail(T')=Mp+y+o(1)$ by the normal tail
estimate, and $\log T'-\log T=O(1/(mqT^2))$. Substitution in
\equationref{explicit-center} gives $b_{m,T'}-b_{m,T}=o(1)$.
Since $\rho_M>T'$ is infeasibility at this new threshold, the radius
law follows. This proves Theorem~\ref{thm:microfacet}.

\begin{remark}[Comparison in fixed dimension]
The same argument also explains the connection to Janson's
fixed-dimensional covering law~\cite{janson}. For fixed $m\ge1$ let
$L=\log T$ and keep the factorial in the Poisson expectation instead
of applying Stirling's formula. Let $N_\lambda$ count all candidates
up to height $T$ in the Poisson sample. For $q=\lambda p/m\sim L$
the endpoint integral gives
\[
 \E N_\lambda\sim \frac{2}{m!}
       \bigl(\sqrt{\pi/2}\,m q T\bigr)^m e^{-mq}.
\]
Thus $\E N_\lambda\to e^{-x}$ at
\[
 \lambda p=mL+m\log L+m\log m+
       \log\!\left(\frac{2(\pi/2)^{m/2}}{m!}\right)+x .
\]
At this load the expected number below $z_0$ tends to zero, so
$\E Z$ has the same limit. The coupling still applies. In particular
$m^2a\to0$, $mqa\to\infty$,
and the net bound tends to zero since $\log B=o(q)$.
The centering here differs from $m q_0-\ell_m$ by $O(1/m)$
as $m$ grows. For a direct geometric comparison, a nonempty cap has
angular radius $\theta$ with $T\tan\theta=\sqrt{\norm Y^2-T^2}$.
Conditional on $\norm Y>T$, this variable has density proportional
to $y e^{-y^2/2}(1+y^2/T^2)^{(m-1)/2}$ on $y>0$, by the radial
Gaussian density. At fixed $m$ its limit is the Rayleigh density.
The proof above controls the covering event directly, without
interchanging a fixed-dimensional limit with $m\to\infty$.
\end{remark}

\subsection*{When a candidate cannot be the nearest facet}

To see why the dimension restriction is necessary at the centering
$b_{m,T}$, consider a candidate whose foot lies close to a face.
Rotating the normal toward that face can lower the scores of all the
selected rows. Unless some other row prevents this improvement,
the candidate cannot minimize the support function. We use this
single rotation to bound the expected number of minimizing candidates
for a deterministic sample size.

\begin{theorem}\label{necessary}
For $m,T\to\infty$ and $q\sim L$ the count $N$ in
Theorem~\ref{thm:microfacet} satisfies
\begin{equation}\label{minimizer-bound}
 \Prob(\mathcal F)\le
 \bigl[1-\exp\{-(2+o(1))q/m\}\bigr]\E N+o(1).
\end{equation}
Consequently $pM_*-b_{m,T}$ converges to the standard Gumbel law
if and only if $m=o(L)$. If $L=o(m)$, the probability of feasibility at
$Mp=b_{m,T}+x+o(1)$ tends to zero for every fixed $x$. More precisely,
at
\[
 Mp=b_{m,T}-s_T^{-1}\log(m/L)+x+o(1)
 \quad\text{with }L=o(m),
\]
we have $\limsup\Prob(\mathcal F)\le\min(1,2e^{-x})$.
\end{theorem}

\begin{proof}
If the sample is feasible and the origin is in the interior of
the hull, at least one candidate minimizes the support function.
We bound the expected number of such candidates. For a prescribed
$k$-set, condition on the candidate event and the height $z$.
The conditional law of the simplex is the one used above, since
the probability that all remaining rows fall on the required side
depends only on $z$. Given the selected simplex, the remaining
$M-k$ rows are independent Gaussian rows truncated at score $z$
along its normal $u$.

The shorter the distance from the foot to the nearest face, the
smaller the rotation needed. Let $h=\min_i d_i$ be this distance
and put $\nu=\sqrt{2/\pi}=\E|G_1|$. The tilt in the distribution of
$l$ gives the identity and bound
\[
 \E\min_i l_i=\frac{\E\min_i|G_i|}{k\nu}\le\frac{1}{k^2\nu^2}.
\]
Indeed the common radial factor cancels by independence of radius
and direction. The half-normal survival probability at $t\ge0$
is at most $e^{-\nu t}$, since its hazard is increasing from $\nu$.
For example, the reciprocal hazard is
$\int_0^\infty e^{-tx-x^2/2}\,\dd x$.
Select the index of the smallest barycentric coordinate. The
conditional $\chi_3$ law for that index, with mean $2\nu$, gives
\[
 \E[h\mid z]\le
 \frac{\sqrt{2\pi}}{k^2\sqrt{1-1/k}},
\]
using $1-2l_i+kl_i^2\ge1-1/k$.

Rotate $u$ toward an outward face normal attaining $h$. Choose the
angle $\theta=2\arctan((1+1/m)h/z)$ just beyond the angle at which
the largest selected score returns to its initial value. Indeed,
this largest score is now $z\cos\theta+h\sin\theta<z$ by the
half-angle identity. If none of the remaining rows crosses $z$, the
original candidate cannot minimize the support function. Equality
for any such row has conditional probability zero.

For one truncated row let $a_z$ be its probability of crossing,
conditional on the simplex. Before truncation, its projection onto
the rotation plane has uniform angle conditional on its radius.
Only radii greater than $z$ allow scores above $z$. At each such
radius the angles giving these scores form an interval, and
rotating it through $\theta$ adds length at most $\theta$.
Integrating over the radius and then conditioning on truncation
gives the first bound below. The second follows by ignoring the
initial score in the numerator.
\[
 a_z\le\frac{\theta e^{-z^2/2}}{2\pi\Phi(z)},\qquad
 a_z\le\frac{\tail(z)}{\Phi(z)} .
\]
Restrict to $T-1/(T\sqrt{mq})\le z\le T$. There $a_z=o(1)$ uniformly,
$z\sim T$ and $e^{-z^2/2}\sim\sqrt{2\pi}\,Tp$. Using
$\theta\le2(1+1/m)h/z$ yields
\[
 (M-k)\E[a_z\mid z]\le(2+o(1))q/m.
\]
Conditional on the simplex, crossings by the remaining rows are
independent. Averaging the probability of no crossing over the
simplex and applying Jensen's inequality gives a lower bound of
$\exp\{-(2+o(1))q/m\}$. By the endpoint estimate, the fraction of the
expected count at omitted heights is at most $C e^{-\sqrt{mq}/2}$,
which is $o(\min(1,q/m))$. Thus the rotation excludes a
fraction at least $\exp\{-(2+o(1))q/m\}$ of the expected count.
Adding the probability that the hull fails to contain the origin
in its interior gives \equationref{minimizer-bound}.

If $m/L$ fails to tend to zero, pass to a subsequence on which $q/m$
is bounded at $Mp=b_{m,T}+x+o(1)$. For some fixed $\delta>0$ the
upper limit of feasibility is at most $(1-\delta)e^{-x}$.
For fixed $x$ sufficiently large this is strictly less than
$1-\exp(-e^{-x})$. This rules out the stated Gumbel law. Conversely
Theorem~\ref{thm:microfacet} gives that law for $m=o(L)$.
If $L=o(m)$, the prefactor in \equationref{minimizer-bound} tends to zero.
At the shifted load, concavity at $r_T$ gives
\[
 m\Psi_T(q)\le\ell_m+\log(m/L)-s_Tx+o(1).
\]
Since $q\sim L$, the intensity formula and $1-e^{-t}\le t$ give
the last bound.
\end{proof}

\section{A shifted Gumbel law at comparable scales}\label{ratio:main}

Almost surely the foot lies in the relative interior of a candidate
facet. Its normal is therefore a local minimum of the support
function. When the dimension and the logarithm of the threshold are
comparable, a lower minimum can lie a vanishing angular distance
away. To count only the nearest facet, we compare each candidate
with nearby directions and then with the rest of the sphere.

In this section and the next, take any sequence $m,T\to\infty$ with
\[
    L/m\to c\in(0,\infty),\qquad b=b_{m,T}.
\]
Constants in the estimates may depend on the limiting ratio $c$.
We keep the definitions of $N$, $r_T$ and $s_T$ from
Section~\ref{sec:microfacet}. In particular $\E N\to1$ at $Mp=b+o(1)$.
The factor in the exponent below is the limiting probability that a
candidate has no better direction nearby.

\begin{theorem}\label{main}
There is a number $\alpha(c)$, defined in \equationref{alpha}, with
$0<\alpha(c)\le1$, such that for each fixed $x\in\R$,
\[
 \Prob\{pM_*-b\le x\}\longrightarrow
       \exp\{-\alpha(c)e^{-x}\}.
\]
Thus $pM_*-b-\log\alpha(c)$ has the standard Gumbel limit.
\end{theorem}

Section~\ref{ratio:examples} will show that $\log\alpha(c)<0$.
The shift reflects the possibility that several nearby facets
belong to the same region of feasible directions. We derive the
probability of no local improvement here and bound it in
Section~\ref{ratio:examples}.

\paragraph{The deterministic terms in the center.}
Equation~\equationref{explicit-center} applies since $m=O(L)$. Its correction
$m(\log L+c_*)/L$ is of order $\log L$ and must be retained to
identify a shift of order one. Using $\log m=\log L-\log c+o(1)$
to separate the constant from the diverging terms, we obtain the
centering for a standard Gumbel limit in units of $pM_*$
\begin{equation}\label{absolute}
  m q_0+\left(\frac{m}{L}-\frac12\right)\log L+C(c),
 \qquad
 C(c)=\frac{c_*}{c}+\frac12\log\frac{2c}{\pi}+\log\alpha(c).
\end{equation}
The coefficient of $\log L$ involves the actual ratio $m/L$. The
assumption $L/m\to c$ alone does not ensure that
$(m/L-1/c)\log L$ tends to zero. For instance, if
$m=\lfloor L(1+1/\log L)\rfloor$, then $c=1$, but replacing $m/L$
by one would drop a term tending to one. At $c=1$ the constant
simplifies to $1+\log\alpha(1)$. Equation~\equationref{twovertices} bounds
this number from above by a one-dimensional integral.

\subsection{The view from a candidate}

We compute the expected number of minimizing candidates by integrating
over their heights. At each height we insert a candidate and ask
whether any direction has a smaller maximum score. Take a Poisson
number of rows with mean $\lambda$ satisfying $\lambda p=b+x+o(1)$
and put $q=\lambda p/m$. Then $q\sim L$ and $q/m\to c$. Keep the
sampling law fixed while varying the height
\[
 z_y=T-y/(mqT),\qquad y\ge0.
\]
We recall the intensity and the conditional law from
Sections~\ref{facet-upper} and~\ref{sec:microfacet}.

\paragraph{Height intensity.}
The expected number of candidates in a height interval $\dd z$ is
\[
 \frac{\lambda^k}{k!}\,2^{1-k}k\sqrt{2/\pi}\,
 e^{-kz^2/2-\lambda\tail(z)}\,\dd z .
\]
In the depth variable $y$, denote the density of this expected count
by $g_m(y)$ and extend it by zero beyond the range of positive heights.
Then
\begin{equation}\label{intensity}
 g_m(y)\to e^{-x-y},\qquad g_m(y)\le C_x e^{-y/2}.
\end{equation}
For the exponential bound, the logarithmic derivative in $z$ is at
least $mqT/2$ on $[0,T]$. It is asymptotic to $mqT$ on
bounded $y$-intervals. Stirling's formula at $T$ gives
$g_m(0)\sim e^{m\Psi_T(q)-\ell_m}$ since $mqp\to0$, and Taylor
expansion at $r_T$ gives the asserted limit.

\paragraph{Conditioning by insertion.}
An expected sum over candidates can now be evaluated by integrating
against $g_m(y)\,\dd y$ after inserting a distinguished simplex at
height $z=z_y$. This is the multivariate Mecke formula
\cite[Theorem 4.4]{lp}. Choose the simplex independently of the
original sample, with the foot condition imposed. Its normal $u$ is
uniform. Delete all original rows with score above $z$ at $u$ and
insert the simplex. Deletion gives exactly the law of the remaining
Poisson points conditioned on an empty outer half-space. We keep
$y$ fixed throughout the local comparison.

\paragraph{Simplex geometry.}
Translate the inserted simplex by $-zu$ to obtain $K$ in the
$m$-dimensional tangent space $u^\perp$. Almost surely $0$ lies
in its interior. Its polar $K^\circ$ consists of the vectors $v$
such that $g\cdot v\le1$ for every $g\in K$. A face close to the
foot gives a polar vertex far from zero. To describe these vertices
at the scale of the smallest face distances, write $v_{mi}$ for the
vertices of $P_m=m^{-2}K^\circ$. Index them by increasing barycentric
coordinate $l_i$ of zero at the vertex of $K$ opposite the associated
face. A Gram matrix records all pairwise inner products of a list
of vectors. Here we use the Gram matrix $W$ of $m$ independent
standard Gaussian rows in $\R^{m+2}$. Its inverse appears because
finding a vertex amounts to solving the simultaneous equations of
the faces that meet there. With auxiliary vectors $a_i$, the
representation is
\begin{equation}\label{gram}
 v_{mi}\cdot v_{mj}
 =\frac{a_i^\top W^{-1}a_j}{m^4 l_i l_j},
 \qquad
 a_i\cdot a_j=\ind_{\{i=j\}}-l_i-l_j+k l_i l_j .
\end{equation}
Here the $l_i$ are the ordered values of $|G_i|/\sum |G_j|$ for
independent standard normals, with the law tilted by
$\sum |G_j|/(\sqrt{k}\norm G)$ divided by its mean. Conditional on
these coordinates, $W$ has the Gaussian Gram law just described,
independently of the choice of vectors $a_i$ realizing the second
identity.

To derive the representation, use the notation of
Section~\ref{sec:microfacet} and take
$a_i=(I+tt^\top)^{1/2}U^\top e_i$ and $W=D'D'^\top$.
Each vertex of the rescaled polar is the negative gradient of the
corresponding barycentric coordinate divided by $m^2 l_i$. Taking
inner products gives the first identity. For the second, write
$e=k^{-1/2}\mathbf 1$. Since $UU^\top=I-ee^\top$ and
$Ut=e-\sqrt{k}\,l$, we have
\[
  U(I+tt^\top)U^\top
    =I-ee^\top+(e-\sqrt{k}\,l)(e-\sqrt{k}\,l)^\top.
\]
The two $ee^\top$ terms cancel, giving the second identity in
\equationref{gram} without any smallness assumption on $t$.
To identify the law of the Gram matrix, apply Gram--Schmidt before
the determinant tilt on $D'$. The coefficients along the previous
orthonormalized rows are independent standard normals, independent of
the chi-distributed residual lengths. The tilt multiplies the density
by the product of those lengths, increasing each degree of freedom
by one. This changes the number of Gaussian columns in the Gram law
from $m+1$ to $m+2$.

\paragraph{Projecting onto the first vertices.}
We shall approximate the polar by the span of its first vertices.
For this we need a bound on the distance of each remaining vertex
from that span. Let $\Pi_r$ project onto the span of the first $r$
polar vertices, where $0\le r<m$. For $i>r$, conditional on the
barycentric coordinates,
\begin{equation}\label{schur}
 \norm{(I-\Pi_r)v_{mi}}
 \ \stackrel{\rm law}{=}\ 
 \frac{\norm{a_i^\perp}}{m^2 l_i\chi_{r+3}},
 \qquad \norm{a_i^\perp}\le1+\sqrt{k}\,l_i .
\end{equation}
Here $a_i^\perp$ is the component perpendicular to the span of
$a_1,\ldots,a_r$. Any $m$ of the $a_i$ are linearly independent.
Rotate the span of the first vectors into the first $r$ coordinates.
The squared projection error involves minimizing the quadratic form
of $W^{-1}$ over those coordinates. By the Schur complement this
leaves the inverse of the bottom principal block of $W$, which is
the Gram matrix of an $(m-r)\times(m+2)$ standard Gaussian matrix.
Rotate $a_i^\perp$ to the first axis in that block. The first
diagonal entry of the inverse is the reciprocal squared distance
of one Gaussian row from the span of the other $m-r-1$. This gives
\equationref{schur}. Only the marginal laws of these distances will be
needed.

\subsection{How far away can a better direction be?}

Consider a direction $u\cos\theta+w\sin\theta$ with $w$ a unit
tangent vector. We call it better if every score is strictly below
$z$, the height of the inserted simplex. For $0<\theta<\pi$ the
inserted rows alone impose the condition
\begin{equation}\label{support}
 \max_{g\in K}g\cdot w < z\tan(\theta/2).
\end{equation}
The smallest face distances suggest measuring the right side in
units of the inverse square of the dimension. We therefore set
$r=2m^2z\tan(\theta/2)$. In the range $T\theta\le1$ this variable
is uniformly asymptotic to $m^2T\theta$.

\begin{lemma}\label{annuli}
Let $B=C_0\sqrt{mq+m^2}$ with $C_0$ sufficiently large. Under the
insertion law at $z_y$, the probability of a better direction with
$r\ge D$ and $\theta\le 6B/T$ vanishes as first $m\to\infty$ and
then $D\to\infty$. Moreover, the probability of finding no better
direction anywhere in $0<\theta\le 6B/T$ has positive lower limit.
\end{lemma}

\begin{proof}
We need two estimates on the ordered $l_i$. The first keeps the
polar vertices under control with arbitrarily high probability.
Given any small error probability, we can choose $\gamma>0$ so that
outside an event of at most that probability,
\begin{equation}\label{order}
 l_i\ge\gamma i/m^2\qquad (1\le i\le k).
\end{equation}
Indeed, with high probability $\sum|G_i|\le2m$, and the count with
$|G_i|\le2\gamma j/m$ has mean at most $C\gamma j$. The probability
of at least $j$ successes is at most $(eC\gamma)^j$. Summing over
$j$ gives the claim, since the normalized tilt is bounded.

For the second assertion of the lemma we need all the polar vertices
to be small with positive probability. For one fixed small $\gamma>0$
and every fixed $A>0$, the stronger event
\begin{equation}\label{large}
 l_i\ge\gamma(A+i)/m^2\quad\text{for all }i
\end{equation}
has positive lower limiting probability. To see this, condition on
all $|G_i|\ge2\gamma A/m$, an event of asymptotically positive
probability. The variables remain independent under this conditioning,
and the expected count below $2\gamma(A+j)/m$ is now at most
$C\gamma j$ with an absolute $C$ for all large $m$. The same sum
and the high probability bound on $\sum |G_i|$ give the claim before
tilting. The normalized tilt is bounded and tends to one in
probability, so the positive lower limit persists.

\paragraph{Angles below $1/T$.}
We work conditionally on any $l$ satisfying \equationref{order}, with
bounds uniform in these coordinates. Take dyadic bands
$d\le T\theta\le 2d$, starting at $d=D/(2m^2)$ and stopping once
the bands cover $T\theta\le1$. Write $s=m^2d$. By \equationref{support},
$w\in 2sP_m$. The retained rows with scores in $[z-2d/T,z-d/T]$
at $u$ restrict the possible directions further. Their number $n$
has Poisson mean at least $\lambda d\phi(T)/T\ge mqd$. Hence
$n\ge c_1s$ except with probability at most $e^{-c_2 s}$, for fixed
positive $c_1,c_2$. Their tangent components form an independent
standard Gaussian matrix $A_d$. A better direction must satisfy
$A_dw\le8\mathbf1$, since
\[
 \frac{z-(z-2d/T)\cos\theta}{\sin\theta}\le 4+4d\le8 .
\]

At comparable scales the number of nearby faces can be of the same
order as the number of retained rows in the band. To apply the net
estimate, we project onto a small fraction of that many dimensions.
Choose $j=\min(m,\lfloor\delta s\rfloor)$ with $\delta>0$ small
depending on $c$. Write $w=w_0+w_1$ for the projections onto the
span of the first $j$ polar vertices and its orthogonal complement.
If $j=m$ then $w_1=0$. Otherwise take $D$ large so that $j\ge2$.
By \equationref{schur} and $\E\chi_{j+3}^{-4}=1/[(j+1)(j-1)]$,
\begin{align}
 \sum_{i>j}\E\left[(2s\norm{(I-\Pi_j)v_{mi}})^4\mid l\right]
 &\le C_\gamma\frac{s^4}{j^2}
       \left(\sum_{i>j}i^{-4}+m^{-5}\right)
 \le \frac{C_{\gamma,\delta}}s .\label{fourth}
\end{align}
Here we used $s=O_\delta(m)$ when $j<m$. The fourth moment of a
Gaussian length gives the same bound up to a factor of three after
applying $A_d/\sqrt n$, conditional also on $n\ge1$. Markov's
inequality and a union bound control the largest projected vertex
and its image. By convexity, except with probability
$C_{\gamma,\delta,\epsilon}/s$, every such $w$ satisfies
\[
 \norm{w_1}\le\epsilon,\qquad
 \norm{A_dw_1}\le\epsilon\sqrt n .
\]

To apply the net estimate, put $f(t)=\min(1,(t-9)_+)$ and
$\eta=\E f(G)>0$ for a standard normal $G$. Conditional on the
simplex and $n$, the restriction of $A_d$ to the chosen subspace has
norm at most $4\sqrt n$ except with probability $e^{Cj-c_3 n}$, by
chi-squared tails on a $1/2$-net. The empirical average of $f$ on
projections is then $4$-Lipschitz. Hoeffding's inequality~\cite{hoeffding} on an
$\eta/16$-net gives a lower bound of $\eta/4$ on the whole unit
sphere of the subspace except with probability $C e^{Cj-c_4 n}$.
Choose $\delta$ small enough that the exponent is bounded above by
a negative multiple of the sample size when $n\ge c_1 s$. If
$\epsilon<\min(1/20,\sqrt\eta/8)$, the bound
$\norm{w_0}\ge1-\epsilon$ forces at least $\eta n/4$ coordinates
of $A_dw_0$ above $8+1/2$. This contradicts $A_dw\le8\mathbf1$
and $\norm{A_dw_1}\le\epsilon\sqrt n$.
Summing the errors over the dyadic bands gives $O_{\gamma,c}(1/D)$.

\paragraph{Angles from $1/T$ to $6B/T$.}
With probability tending to one every original row has norm at most
$\sqrt{T^2+B^2}$. The expected number of exceptions is at most
$\lambda T^k\exp(-(1-T^{-2})(T^2+B^2)/2)=o(1)$ by the Gaussian
exponential moment, for $C_0$ large. Take a net in the annulus of
angular mesh $1/(8BT)$ and size at most $(C B^2)^k$ by packing.
At each center $v$, the event
\[
 T+1/T\le Y\cdot v\le T+2/T,\qquad Y\cdot u\le z
\]
has probability at least $c_5 p$ for one original row. Conditional
on the first score, the other score has mean at most $T+2/T$ and
standard deviation at least $1/(2T)$. The row survives deletion
and exceeds $T$ throughout the net ball, since its tangent length at
$v$ is at most $B$ under the norm bound. The error is at most
$(CB^2)^k e^{-c_5mq}+o(1)=o(1)$. This bound uses only original
rows, so it remains valid conditional on the inserted simplex.
Letting the exceptional probability in \equationref{order} decrease to
zero now proves the first assertion.

\paragraph{A positive chance of no improvement.}
Fix $\gamma$ as in \equationref{large} and take $D$ large enough that
the preceding conditional error is less than $1/4$. For $r<D$ we
can exclude improvement by requiring $\max_i\norm{v_{mi}}<2/D$,
since \equationref{support} requires $2w/r\in P_m$. Conditional on $l$
satisfying \equationref{large}, apply the small-ball bound
$\Prob(\chi_3<t)\le Ct^3$ in \equationref{schur} with projection index
$r=0$. This gives
\[
 \Prob\{\max_i\norm{v_{mi}}\ge 2/D\mid l\}
 \le C_\gamma D^3(A^{-2}+m^{-7/2}).
\]
Choose $A$ large after fixing $D$. The two error bounds then sum
to less than $1/2$ for all large $m$. The positive probability of
\equationref{large} completes the proof.
\end{proof}

\subsection{A limit for the nearby directions}\label{ratio:local}

For bounded $r$, the competition between the inserted simplex and
the retained rows takes place on two related scales. A tangent face
at distance of order $m^{-2}$ permits a rotation of order $1/(m^2T)$.
The axial scores of the retained rows that can prevent such a
rotation are typically within order $1/(m^2 T)$ of $z$. We derive
the joint limit of the polar vertices and the scores of these rows,
then show that the probability of an obstruction by a deeper row
vanishes as the depth cutoff grows.

\paragraph{The limiting vertices.}
The smallest barycentric coordinates, after rescaling, converge to
the first points of a Poisson process. Let
$\xi_1<\xi_2<\cdots$ be the points of a Poisson process on
$(0,\infty)$ of rate $2/\pi$. For each fixed $a$, the first $a$
rescaled coordinates $m^2l_i$ converge jointly to the corresponding
$\xi_i$. Indeed, the absolute normal density at zero is
$\nu=\sqrt{2/\pi}$, and the sum of the absolute normals divided by
$m$ tends to $\nu$. The counts of $m|G_i|/\nu$ in disjoint bounded
intervals have a multinomial law converging to independent Poisson
counts of rate $\nu^2$. The normalized tilt tends to one in mean.

A matrix of inner products of independent standard Gaussian rows
has a Wishart distribution. Its inverse, when it exists, has an
inverse Wishart distribution. The consistency used here is the
principal submatrix property of this family~\cite{dawid,swg}.
We give the projection argument for our dimensions.

To describe the inner products, let $\mathcal B$ be an independent
random positive definite array whose first $a$ rows and columns have
the law of $(XX^\top)^{-1}$ for an $a\times(a+2)$ standard Gaussian
matrix $X$. These laws are consistent. To restrict an inverse Gram
matrix to $a$ indices, project the corresponding Gaussian rows off
the remaining rows before taking the Gram inverse. This leaves
$a+2$ Gaussian coordinates. Apply the same argument to \equationref{gram}
on the span of the first $a$ vectors $a_i$. Since their Gram
matrix tends to the identity, we obtain
\[
 (v_{mi}\cdot v_{mj})_{i,j\le a}
 \ \Longrightarrow\
 \left(\frac{\mathcal B_{ij}}{\xi_i\xi_j}\right)_{i,j\le a}.
\]
More explicitly, use Gram--Schmidt in index order to choose an
orthonormal basis of this span. The matrix of coefficients in that
basis tends to the identity in probability, independently of the
rotated Gaussian Gram matrix.

Realize the limiting Gram array by vectors $v_i$ in $\ell^2$ using
successive Cholesky factors. Almost surely $\sum_i\norm{v_i}^2<\infty$.
Indeed, $\xi_i/i\to\pi/2$ almost surely and $\E\mathcal B_{ii}=1$
by the inverse $\chi_3^2$ law, so the sum has finite conditional
expectation given the Poisson points. The finite-dimensional vertices
satisfy the following uniform tail bound for every $\epsilon>0$.
\begin{equation}\label{tails}
 \lim_{a\to\infty}\limsup_m
 \Prob\left\{\sum_{i>a}\norm{v_{mi}}^2>\epsilon\right\}=0 .
\end{equation}
On \equationref{order} the conditional expectation of the sum is at most
$C_\gamma\sum_{i>a} i^{-2}+O(m^{-2})$ by \equationref{schur}. Apply Markov's
inequality, then let the exceptional probability in \equationref{order}
decrease to zero. The same calculation shows that the full sum is
bounded in probability.

\paragraph{The limiting row scores.}
The second Poisson process records the rescaled deficits of the
retained rows below the candidate height. Independently of the
vertices, take a Poisson process $0<s_1<s_2<\cdots$ of rate $c$.
Conditional on the vertices, attach to each point an independent
centered Gaussian sequence $(Z_{ji})_{i\ge1}$ with covariance
$v_i\cdot v_{i'}$ between coordinates $i,i'$. These are the limiting
tangent scores at the polar vertices. For $a=(a_i)_{i\ge1}$ in
\[
 \mathcal A=\{a_i\ge0,\ \sum_i a_i\le1\}
\]
write $V(a)=\sum_i a_i v_i$ and $Z_j(a)=\sum_i a_i Z_{ji}$.
We place any unused mass at zero. The set $\mathcal A$ is compact
in the topology of coordinatewise convergence. Both maps are
continuous since $v_i\to0$ and $Z_{ji}\to0$ almost surely. The latter
follows from $\E[\sum_i Z_{ji}^2\mid(v_i)]=\sum_i\norm{v_i}^2$.
Thus it suffices to specify Gaussian evaluations on the vertices,
without using a Gaussian vector with identity covariance in the
whole infinite-dimensional space.

For $D>0$ let $E_D$ denote the limiting event of an improvement
below this cutoff in the rescaled angle. In terms of the norm and
the row scores, it is the event that there exists $a\in\mathcal A$
satisfying
\begin{equation}\label{local-limit}
 \norm{V(a)}>2/D,\qquad
 2Z_j(a)<s_j\norm{V(a)}^2\quad\text{for every }j .
\end{equation}
The limiting probability of no local improvement is
\begin{equation}\label{alpha}
 \alpha(c)=\lim_{D\to\infty}\Prob(E_D^c).
\end{equation}
The events increase with the cutoff, so the limit exists. We shall
also see that at each fixed $D$ only finitely many rows can obstruct
\equationref{local-limit} almost surely.

\begin{lemma}\label{local}
For every fixed $D>0$ and $y\ge0$, the probability of a better
direction with $r<D$ under insertion at $z_y$ tends to $\Prob(E_D)$.
In particular $\alpha(c)>0$.
\end{lemma}

\begin{proof}
For a retained row let $g$ denote its tangent component and write
its axial score as $z-s/(m^2z)$. The rescaled deficits $s\ge0$
form a Poisson process with intensity density
\[
 f_m(s)=\frac{\lambda\phi(z)}{m^2z}
       \exp\left(\frac{s}{m^2}-\frac{s^2}{2m^4z^2}\right).
\]
This density tends to $c$ uniformly on bounded intervals and is at
most $C e^{s/m^2}$. The tangent marks are independent standard
Gaussian vectors.

We encode both the angle and the tangent direction in a point of
the rescaled polar. For $0<r<D$ write $v=2w/r$. By \equationref{support},
all selected scores decrease precisely when $v$ belongs to the
interior of $P_m$. For a retained row, substituting
$\tan(\theta/2)=1/(m^2z\norm v)$ gives the exact condition
\begin{equation}\label{exact}
 2g\cdot v<s\norm v^2+2/m^2-s/(m^4z^2).
\end{equation}
The angular restriction is $\norm v>2/D$. Since the sample is finite
and $0$ lies in the interior of $P_m$, any point of the closed polar
satisfying the strict inequalities can be moved slightly toward zero
while preserving them. Thus we may optimize over convex combinations
of the vertices and zero.

\paragraph{Truncating the rows.}
For $\norm v\ge2/D$ the right side of \equationref{exact} is at least
$2s/D^2$ for all large $m$. A linear functional on the polar attains
its maximum at a vertex. Conditional on the vertices, the probability
that a single mark $s$ can obstruct some such $v$ is therefore at most
\[
 \sum_i \exp\!\left(-\frac{s^2}{2D^4\norm{v_{mi}}^2}\right).
\]
If $\sum_i\norm{v_{mi}}^2\le R$ and $s^2\ge2D^4R$, this sum is at
most $\exp(-s^2/(2D^4R))$. Indeed $e^{-b/t}/t$ is increasing on
$0<t\le R$ when $b\ge R$. Multiplying by the intensity bound $C e^s$
and integrating above $H$ shows that the probability of any
obstruction there tends to zero as $H\to\infty$, uniformly in large
$m$ after choosing $R$ large. The same argument for the limiting
vertices proves that only finitely many rows can obstruct an
improvement. It remains to consider $s\le H$.

\paragraph{Convergence for bounded marks.}
Condition on a fixed number of marks in $(0,H]$. Before ordering,
their locations converge to independent uniform variables. For any
fixed number of vertices, conditioning on the Gram matrices gives
joint convergence of these matrices and the corresponding Gaussian
evaluations. To test all inequalities at once in the limiting
configuration, maximize over $\mathcal A$ the smallest slack,
\[
 \min\left\{\norm{V(a)}^2-4/D^2,\
       \min_{j:\,s_j\le H}\bigl(s_j\norm{V(a)}^2-2Z_j(a)\bigr)\right\},
\]
where the inner minimum is omitted when there are no marks. By
continuity this maximum equals the supremum over finitely supported
rational coefficients in $\mathcal A$ and is therefore measurable.
Almost surely the tests with bounded marks detect $E_D$ once the
integer cutoff $H$ is large enough, by the preceding tail bound.

Define the analogous finite-dimensional maximum using \equationref{exact}.
In each case an improvement exists precisely when the maximum is
positive. Restricting to the first $b$ vertices gives convergence of
the maxima by continuity on a finite simplex. Removing this restriction
changes the maxima by quantities tending to zero in probability as
$b\to\infty$, by \equationref{tails} and the corresponding Gaussian bound.
Indeed, for each mark the conditional expected sum of squares of the
omitted evaluations equals the sum of the omitted squared lengths.
The norm of the omitted part of a convex combination is bounded by
the largest omitted norm, and the full norms are tight. These estimates
give convergence of the unrestricted maxima.

\paragraph{Why equality has probability zero.}
To pass to the probabilities of strict improvement we must exclude
an atom at zero in the limiting maximum. Almost surely no individual
limiting vertex has norm $2/D$, by the continuous distribution of
$\xi_i$. If there are no marks this suffices, since the norm of a
convex combination is at most the largest vertex norm.

Otherwise condition on the ordered marks divided by their maximum,
the vertices and all Gaussian evaluations. With $n\ge1$ marks, the
largest has conditional density $nt^{n-1}/H^n$ on $(0,H)$ and scales
all marks together. Suppose the displayed maximum is zero at one
positive scale, and take a maximizing convex combination. Increasing
the scale makes every row inequality strict at this combination,
since its norm is positive.

If the norm equals $2/D$, an arbitrarily small perturbation of the
coefficients can increase it. Every finite Gram block is positive
definite almost surely, so the vertices are distinct and nonzero.
The combination must give positive weight to at least two distinct
vectors, allowing for the mass at zero. Transfer a small amount of
mass between these vectors in either direction. Strict convexity of
the squared norm makes one of the two new norms larger, and all the
finitely many strict row inequalities persist. Thus at most one scale
gives equality. The conditional density assigns this scale probability
zero, which proves convergence of the probabilities of strict
improvement. Summing over the tight counts and removing the cutoff
$H$ proves the lemma, with positivity following from Lemma~\ref{annuli}.
\end{proof}

\subsection{Counting the closest facet}

The inserted facet is globally closest precisely when no direction
improves on its height. Far from its normal, the insertion has
negligible effect on this comparison.

Write $G_m(y)$ for the probability that in the original Poisson
sample there is no direction with every score strictly below $z_y$.
Let $H_m(y)$ be the probability that the inserted facet at height
$z_y$ is a global minimizer of the support function. We use these
definitions at positive heights and set the product of the intensity
and the insertion probability to zero elsewhere. We show that for
every fixed $y\ge0$,
\begin{equation}\label{factor}
 H_m(y)=\alpha(c)G_m(y)+o(1).
\end{equation}

Fix $D$. Split the angular range around $u$ into $r<D$, the rest
up to angle $6B/T$, and angles beyond $6B/T$. By Lemma~\ref{annuli}
the probability of an improvement in the middle range vanishes as
first $m$ and then $D$ tend to infinity. Temporarily use $N$, $J$
and $F$ to denote the absence of a better direction in the three
respective ranges. Then
\[
  0\le \Prob(N\cap F)-H_m(y)
    =\Prob(N\cap J^c\cap F)\le\Prob(J^c).
\]
The lemma covers all improving directions, including those that
are not facet normals. We now show that, up to a vanishing error,
the events $N$ and $F$ depend on disjoint parts of the sample.

Discard all original rows with squared norm above $T^2+B^2$.
This changes the sample with probability $o(1)$ by
Lemma~\ref{annuli}. The inserted rows satisfy the same bound with
probability $1-o(1)$. Indeed, before imposing the foot condition
their total squared tangent length has the $\chi^2_{mk+m}$ law,
independently of height, by the Gaussian decomposition of
Section~\ref{facet-upper}. Conditioning on the foot increases the
tail bound by at most a factor $2^m$. By the choice of $C_0$ the
bound still tends to zero.

Under this norm bound a row scoring at least $z_y$ in any direction
is within angle $2B/T$ of that direction, since $y$ is fixed.
Thus the test for an improvement with $r<D$ needs only the inserted
simplex and the original rows within angle $3B/T$ of $u$.
Outside angle $6B/T$, no inserted or deleted row can reach $z_y$.
The test there uses only original rows outside angle $3B/T$ of $u$.
Conditional on $u$, the two parts of the truncated Poisson sample
are independent, and the original sample is independent of the
inserted simplex. Rotational invariance makes the two test
probabilities independent of $u$.

For the original sample, the probability of no improvement in the
last range differs from $G_m(y)$ by $o(1)$. Indeed, if the events
differ, every minimizing direction of the original sample must
lie in the cap about the independent uniform normal $u$. The cap
occupies a vanishing fraction of the sphere. We can select any
measurable minimizing direction before drawing $u$, or take the
normal to the unique nearest facet when the origin is in the
interior. This latter event has probability tending to one by
Wendel's formula \cite{wendel} conditional on the sample size.
Together with Lemma~\ref{local}, this proves \equationref{factor}.

\begin{proof}[Proof of Theorem~\ref{main}]
Integrating the insertion probability against the height intensity
gives the expected number of globally minimizing candidates of
height at most $z_y$, namely $\int_y^\infty g_m(t)H_m(t)\,\dd t$.
When the origin is in the interior, the nearest facet is unique
almost surely. When the origin is outside the hull, the minimum
cannot be positive. Hence, for fixed $y$,
\[
 G_m(y)=1-\int_y^\infty g_m(t)H_m(t)\,\dd t+o(1).
\]
The probability that the random minimum equals a prescribed positive
height is zero. The error is uniformly $o(1)$. In fact, for
$0\le y<mqT^2$ it is exactly minus the probability that the hull
fails to contain the origin in its interior, up to null boundary
events.

We can now replace both factors in the integrand, uniformly in the
lower integration limit. By \equationref{factor},
$g_m(t)(H_m(t)-\alpha(c)G_m(t))$ tends to zero pointwise and has an
integrable majorant. By \equationref{intensity}, $g_m(t)\to e^{-x-t}$
in $L^1$. Since $0\le G_m\le1$, the sum of these two $L^1$ errors
bounds the error in every tail integral. Extending $G_m$ by one
beyond the range of positive heights, we obtain uniformly for $y\ge0$
\[
 G_m(y)=1-\alpha(c)\int_y^\infty e^{-x-t}G_m(t)\,\dd t+o(1).
\]
The function $G(y)=\exp\{-\alpha(c)e^{-x-y}\}$ solves the exact
equation. If the uniform error is $\epsilon_m$, iteration bounds
$\sup_y|G_m(y)-G(y)|$ by $\epsilon_m\exp(\alpha(c)e^{-x})$.
Indeed, the $j$-fold iterated kernel integrates over an ordered
simplex and has mass at most $(\alpha(c)e^{-x})^j/j!$.

At $y=0$ this gives the limiting infeasibility probability under
Poisson sampling. For deterministic $M$ with $Mp=b+x+o(1)$,
use monotonicity and Poisson concentration with means $M\pm M^{2/3}$.
Both means give the same limit parameter since $pM^{2/3}=o(1)$.
Rounding costs at most $p$, and $M_*<M$ is infeasibility at $M$.
This proves the asserted distributional limit.
\end{proof}

\section{How large is the shift?}\label{ratio:examples}

The shift is $\log\alpha(c)$, where $\alpha(c)$ is the probability
that no nearby direction improves on the distinguished candidate in
the limiting comparison. A single vertex of the limiting polar simplex
can certify an improvement. The probability that it does so gives a
lower bound on $1-\alpha(c)$.

\begin{corollary}
The function $\alpha$ is continuous and nondecreasing on $(0,\infty)$,
with limits zero and one at the two ends. With $\nu=\sqrt{2/\pi}$ and
$H$ a $\chi_3$ random variable,
\[
  \alpha(c)\le \E\frac{cH}{\nu+cH}<\frac{2c}{1+2c}<1-e^{-2c}.
\]
\end{corollary}
\begin{proof}
A mark blocks the first vertex $v_1$ in \equationref{local-limit} if
$2Z_{j1}\ge s_j\norm{v_1}^2$. Conditional on $v_1$, the number of
blocking marks is Poisson with mean
\[
 c\int_0^\infty \tail(s\norm{v_1}/2)\,\dd s
       =\frac{c\nu}{\norm{v_1}}.
\]
In the absence of such marks, the vertex witnesses $E_D$ for all
sufficiently large $D$. By the limiting Gram law,
$\norm{v_1}^{-1}$ has the law of $\xi_1 H$, where the factors are
independent and $\xi_1$ is exponential of rate $\nu^2$. Averaging
the probability of no blocking marks first over the exponential
variable and then over $H$ gives $\E[\nu/(\nu+cH)]$. Taking the
complement gives the first inequality. For the second, apply
Jensen's inequality to the strictly concave function
$h\mapsto ch/(\nu+ch)$ and use $\E H=2\nu$. The inequality is
strict since $H$ is nondegenerate. The last follows from
$1+2c<e^{2c}$.

By Poisson superposition, increasing the rate adds constraints to
\equationref{local-limit}. This proves monotonicity.

For continuity we use the fact that Theorem~\ref{main} holds along
every sequence with a positive finite limiting ratio. Let $c_j\to c>0$.
Since $T$ may take real values, we can set $T_j=\exp(c_jm_j)$ to
obtain the desired ratio exactly. For each $j$ choose $m_j\ge j$
so large that the distribution function of $pM_*-b$ at zero is
within $1/j$ of $\exp(-\alpha(c_j))$. This is possible by the
fixed-ratio limit. Along the resulting diagonal sequence the ratio tends
to $c$, so the same distribution functions converge at zero to
$\exp(-\alpha(c))$. This proves continuity. For $c_j\to\infty$ the
same distribution functions tend to $e^{-1}$ by
Theorem~\ref{thm:microfacet}, so $\alpha(c_j)$ tends to one.
The upper bound gives the limit at zero.
\end{proof}

\paragraph{A common random threshold.}
To couple the tests defining $\alpha$ across rates, take the arrivals
$t_j$ of a rate-one Poisson process and put $s_j=t_j/c$, keeping
the vertices and Gaussian marks fixed. For $a\in\mathcal A$ with
$V(a)\ne0$, only a mark with positive score can rule out $a$.
Write $W(a)$ for the first rate at which a mark blocks $a$ and
$W$ for the supremum of these rates. Thus
\[
 W(a)=\inf_{j:\,Z_j(a)>0}\frac{t_j\norm{V(a)}^2}{2Z_j(a)},
 \qquad W=\sup_{a:\,V(a)\ne0}W(a),
\]
where the empty infimum is $+\infty$.

Every finite infimum is attained, even for coefficients chosen
after observing all the marks. Indeed, almost surely
$\sup_i |Z_{ji}|/t_j\to0$. Conditional on the vertices, the second
moment of $\sup_i |Z_{ji}|$ is at most $\sum_i\norm{v_i}^2$.
Borel--Cantelli gives sublinear growth in $j$, while $t_j/j\to1$.
Since $|Z_j(a)|$ is bounded by the same supremum for all admissible
coefficients, the ratios for each nonzero $V(a)$ eventually exceed
any fixed bound.

For nonzero $V(a)$, the strict inequalities in \equationref{local-limit}
hold for some $D$ precisely when $W(a)>c$. Thus
$\{W>c\}=\bigcup_{D\in\mathbb N,\,D\ge1}E_D$ under this coupling
and $\alpha(c)=\Prob\{W\le c\}$. By the corollary, $W$ is finite
and positive almost surely and its distribution has no atoms.

\paragraph{An example at $L/m\to1$.}
At $Mp=b_{m,T}+o(1)$, corresponding to $x=0$, the expected number
of candidates below height $T$ tends to one. A Poisson limit of mean one
for this count would give a limiting feasibility probability of
$1-e^{-1}\simeq0.632$. The actual limit is $1-e^{-\alpha(1)}$.
Already the bound $\alpha(1)<2/3$ puts this probability below
$1-e^{-2/3}\simeq0.487$.

Integrating against the density of $H$ gives the sharper bound
\[
  \E\frac{cH}{\nu+cH}
    =\nu\int_0^\infty \frac{ch}{\nu+ch}\,h^2 e^{-h^2/2}\,\dd h .
\]
At $c=1$ the integral is about $0.63798$, giving an upper bound
of about $0.472$ on the limiting feasibility probability. This
calculation allows only the first vertex to witness an improvement.
Other vertices and their convex combinations may also do so.

\paragraph{What a second vertex adds.}
The first bound is strict for every finite $c$. To improve it, we
need the probability that the second vertex passes all the tests
while a mark blocks the first. With $Q=cH/\nu$ and $H$ as in the
corollary, we will show that
\begin{equation}\label{twovertices}
  \alpha(c)\le \E\left[\frac Q{1+Q}
    -\frac{Q}{2(1+Q)^2(1+2Q)}\right].
\end{equation}
For $i=1,2$ put $b_i=\xi_i v_i$, $H_i=1/\norm{b_i}$,
$q_i=cH_i/\nu$ and $a_i=v_i/\norm{v_i}^2$. The rescaling by $\xi_i$
separates the Gram array from the arrival times. In particular,
the $H_i$ are exchangeable with the $\chi_3$ marginal law.
Write $d$ for the cosine of the angle between $a_1$ and $a_2$.
Changing the sign of the first Gaussian row in the two-row Gram
construction reverses $d$ and preserves both lengths.

To compute the probability that both vertices pass, count marks
that block at least one of them. Let $G$ be a standard Gaussian
linear functional on their span. Conditional on the vertices, the
mean count is $2c\,\E\max(0,G(a_1),G(a_2))$. By symmetry the expected
maximum is half the expected range. For three real numbers the
range is half the sum of their three pairwise distances. The
probability of no blocking marks is therefore
\[
  \exp\left[-\frac{c\nu}{2}
    \bigl(\norm{a_1}+\norm{a_2}+\norm{a_1-a_2}\bigr)\right].
\]

Subtract this probability from the probability that the second
vertex passes. Bounding the length of $a_2-a_1$ from below by its
projection along $a_2$ shows that the probability that only the
second passes is at least
\[
 e^{-c\nu\norm{a_2}}\left(1-e^{-c\nu\norm{a_1}(1-d)/2}\right),
\]
where $\norm{a_i}=\xi_i H_i$. Independently of the Gram array,
$S=\nu^2\xi_2$ has density $s e^{-s}$ on the positive half-line
and $U=\xi_1/\xi_2$ is an independent uniform variable on $(0,1)$.
Put $x=q_1(1-d)/2$ and $y=q_2$. Averaging first over $S$ and
then over $U$ gives
\[
 \int_0^1\left[(1+y)^{-2}-(1+y+ux)^{-2}\right]\dd u
   = F(x,y):=\frac{x}{(1+y)^2(1+y+x)}
\]
as a lower bound conditional on the Gram array. Reversing the sign
of the first Gaussian row replaces $x$ by $q_1-x$. Since
$F(x,y)+F(x',y)\ge F(x+x',y)$ for nonnegative arguments,
the average over the two signs is at least $F(q_1,q_2)/2$.
To express the remaining bound in terms of just the marginal law,
use the identity
\[
 F(x,y)+F(y,x)-F(x,x)-F(y,y)
 =\frac{(x-y)^2(2x+2y+3)}
 {(1+x)(1+2x)(1+y)(1+2y)(1+x+y)}\ge0.
\]
By exchangeability the probability that only the second vertex
passes is at least $\E F(Q,Q)/2$. Subtracting this positive
quantity from the one-vertex bound proves \equationref{twovertices}.

At $c=1$ the right side is about $0.61243$. At the central load
$x=0$ this gives an upper bound of about $0.458$ on the limiting
probability of feasibility. The bound still tests only two vertices.

\subsection*{The two ends of the range}
We first take $m,T\to\infty$ at fixed $c$ and then vary $c$.
For large ratios a single vertex accounts for the leading
correction. For small ratios the upper bound uses combinations
of vertices.
\begin{theorem}\label{endpoint:both}
As $c\to\infty$,
\[
 1-\alpha(c)\sim\frac{2}{\pi c},\qquad
 \log\alpha(c)=-\frac{2}{\pi c}+o(1/c).
\]
For some absolute constants $0<a<A<\infty$ and all sufficiently small
$c>0$,
\[
 e^{-A/c}\le\alpha(c)\le e^{-a/c}.
\]
\end{theorem}
We prove the two assertions in Appendices~\ref{app:large}
and~\ref{app:small}, respectively.

\section{A weak subspace with all coordinates available}\label{anisotropic}

For a fixed direction and a positive threshold, reducing the score
variance makes each constraint easier to satisfy. Restricting the
search to directions of least variance, however, reduces the
dimension available for the search. We return to the capacity scale
and compare the restricted and unrestricted problems for a deterministic
number of Gaussian rows. The notation in this section is local.

Fix $a,c_0>0$. Let $\Sigma$ be a deterministic covariance matrix on
$\R^N$ with $k\ge2$ eigenvalues equal to $\lambda\downarrow0$ and all
remaining eigenvalues at least $c_0$. We call the $k$-dimensional
eigenspace for $\lambda$ the weak subspace. Given independent standard
Gaussian vectors $Y_i$ in $\R^N$, let $K_N$ be the largest $M$ for which
some unit vector $x$ satisfies
\[
 Y_i\cdot\Sigma^{1/2}x\le a\qquad (1\le i\le M).
\]
Write $K_N^{\rm weak}$ for the same maximum with $x$ confined to the
weak subspace. There the score has variance $\lambda$ in every unit
direction. Put $T=a/\sqrt\lambda$ and $p=\tail(T)$. Let
\[
 n=N-1,\quad m=k-1,\quad d=N-k,\quad
 \rho=m/n,\quad b=d/n .
\]
Here $n$ and $m$ are the dimensions of the full and weak unit spheres,
and $d$ is the codimension of the weak subspace. Thus $\rho+b=1$.
Set $L=\rho\log T$, so that $nL=m\log T$ is the leading term in
the logarithm of the covering number of $S^m$ at angular radius
$1/T$. With $c_*=1+\tfrac12\log(\pi/2)$, define
\[
 q_\Sigma=L+(1-b/2)\log L+c_*-b/2-\tfrac{\rho}{2}\log\rho,
 \qquad w_\Sigma=L^{-1/2}+\frac{\log n}{n}.
\]

\begin{theorem}\label{full-capacity}
If $n,L\to\infty$, then for a sufficiently large constant $K$,
\[
 \Prob\bigl(\bigl|pK_N/n-q_\Sigma\bigr|\le K w_\Sigma\bigr)\to1 .
\]
This includes fixed $k\ge2$ when $\log T/n\to\infty$.
\end{theorem}

When $m\to\infty$, Theorem~\ref{capacity} gives
$pK_N^{\rm weak}/n=L+\rho\log\log T+\rho c_*+o_{\Prob}(1)$.
Subtracting the two capacity estimates yields
\[
 \frac{p}{n}(K_N-K_N^{\rm weak})
 =\frac b2\log L+\frac{\rho}{2}\log\rho
       +b(c_*-1/2)+o_{\Prob}(1).
\]
In particular, when $\rho$ tends to a limit in $(0,1)$, the gain
diverges on this scale. The proof gives the width of a
neighborhood of the weak subspace in which we can attain this gain.

\begin{proof}
For $d=0$ the assertion follows from Theorem~\ref{capacity}, so suppose
$d\ge1$. Write $q=Mp/n$. By monotonicity it suffices to consider
$q=q_\Sigma\pm K_1 w_\Sigma+O(p/n)$ for a large fixed $K_1$.
We need feasibility at the lower load and infeasibility at the
upper load with probability tending to one. Throughout the range
$q=q_\Sigma+O(w_\Sigma)$ we have $q\sim L$, $q=O(\log T)$ and
$\log q=\log L+o(w_\Sigma)$. In particular, the contribution
$O(K_1 w_\Sigma/L)$ to $\log q-\log L$ is $o(w_\Sigma)$ for each
fixed $K_1$. We can therefore choose the constant $K_2$ in the
second moment bound below before fixing $K_1$.

To use the isotropic estimates we transfer the dependence on direction
from the variance to the threshold. In an eigenbasis with the weak
coordinates first, the map $v=\Sigma^{1/2}x/\norm{\Sigma^{1/2}x}$
is a bijection of $S^n$, with inverse
$x=\Sigma^{-1/2}v/\norm{\Sigma^{-1/2}v}$. Put
$\Lambda=\lambda\Sigma^{-1}$ and $s(v)=\sqrt{v^\top\Lambda v}$.
The constraints become $Y_i\cdot v\le Ts(v)$. A component orthogonal
to the weak subspace lowers the threshold. In fact, if $r(v)$ is
the norm of the last $d$ coordinates of $v$, then
\[
 (1-a^2/(c_0T^2))r(v)^2\le 1-s(v)^2\le r(v)^2 .
\]

\paragraph{Contact with an ellipsoid.}
In the upper bound the directional threshold replaces the inscribed
ball by an ellipsoid. By Wendel's formula the hull of the rows contains
the origin in its interior with probability $1-o(1)$. The image of
the unit ball under $\Lambda^{1/2}$ has support function $s$. For a
facet of height $z$ with outward unit normal $v$, the ellipsoid fits
in the corresponding half-space up to scale $z/s(v)$. Since the
facet half-spaces define the hull, the largest centered dilate in
the hull has scale equal to the minimum of these ratios. Feasibility
implies that this scale is at most $T$.

A minimizing facet contains the point of contact $z\Lambda v/s(v)^2$,
which may differ from the perpendicular foot $zv$. Write $a_v$ for
its displacement from the foot. For large $T$ we have
$\Lambda^2\le\Lambda$, so on the feasibility event
\[
 \norm{a_v}^2=z^2\bigl(v^\top\Lambda^2v/s(v)^4-1\bigr)
 \le T^2(1-s(v)^2)\le T^2 r(v)^2 .
\]

We compare the probabilities that a given simplex contains these
two points. For $N$ prescribed rows, orient the hyperplane normal
so the height is positive. In the Gaussian decomposition of
Section~\ref{facet-upper} the normal is uniform and independent of
the height. By rotational invariance and independence of the height,
the conditional probability given $v,z$ that the simplex contains
$zv$ is $P_0=2^{1-N}\sqrt N$.

Let $g$ be the sum of the selected rows divided by $\sqrt N$ and
$g_\perp$ its projection onto $v^\perp$. The common translation of
the rows in the tangent plane is $g_\perp/\sqrt N$. Given $v,z$,
the vector $g_\perp$ is standard Gaussian in $v^\perp$ and independent
of the centered rows. Indeed, conditional on their centered matrix,
choose a unit normal $v_0$ to its row span. The orientation $v$ and
height $z$ depend only on the sign and absolute value of $g\cdot v_0$.
The projection onto $v_0^\perp$ remains an independent standard
Gaussian in that subspace.

Translating $g_\perp$ by $-\sqrt N a_v$ reduces the contact test to
the foot test. Apply H\"older's inequality with exponent $\ell=\sqrt q$
to the Gaussian density ratio. Evaluating its moment by the Gaussian
moment generating function bounds the contact probability by
\[
 P_0^{1-1/\ell}\exp\{(\ell-1)NT^2r(v)^2/2\}
 \qquad (z\le Ts(v)).
\]

In the height integral, the reduction in threshold contributes a
negative quadratic term that dominates the positive one above.
Write $F(z)=e^{-Nz^2/2}\Phi(z)^{M-N}$.
As in Section~\ref{facet-upper}, $(\log F)'\ge nqT/2$ on $[0,T]$,
so the integral up to $Ts(v)$ is at most $2F(Ts(v))/(nqT)$.
With $s=s(v)$, integrating $\phi(x)/\tail(x)\ge x$ for $x\ge0$
gives $\tail(Ts)/p\ge\exp(T^2(1-s^2)/2)$. Hence
\[
 \log\frac{F(Ts)}{F(T)}
 \le -\bigl((M-N)p-N\bigr)T^2(1-s^2)/2 .
\]
The translation contributes $P_0^{-1/\ell}=\exp(O(n/\sqrt q))$,
and its quadratic exponent has relative size
$(\ell-1)N/(nq)=O(q^{-1/2})$. Thus for some $\gamma=1-O(q^{-1/2})$
the expected number of supporting facets with $0<z\le Ts(v)$ that
contain the contact point $z\Lambda v/s(v)^2$ is at most
\[
 \binom MN P_0\sqrt{\frac{2N}{\pi}}\frac{2F(T)}{nqT}
 e^{O(n/\sqrt q)}
 \int_{S^n}e^{-\gamma nqT^2r(v)^2/2}\,\dd\sigma_n(v).
\]
By the calculation in Section~\ref{facet-upper}, the logarithm of
the factor before the integral, divided by $n$, is at most
$\log(Tq)+c_*-q+O(w_\Sigma)$.

It remains to estimate the angular integral. Under the uniform
measure $\sigma_n$, the variable $r^2$ has the beta law with
parameters $d/2,k/2$. Dropping the factor $(1-r^2)^{k/2-1}\le1$
from its density and extending the integral to infinity gives
the upper bound
\[
 \frac{\Gamma(N/2)}{\Gamma(k/2)}
 \left(\frac{2}{\gamma nqT^2}\right)^{d/2}.
\]
By Stirling's formula its logarithm divided by $n$ is
$-b\log T-(b/2)\log q-b/2-(\rho/2)\log\rho+O(w_\Sigma)$.
The error in the gamma terms is $O((\log n)/n)$ even for bounded
$k$. Adding the two estimates gives $q_\Sigma-q+O(w_\Sigma)$.
At the upper load Markov's inequality now proves infeasibility
with probability tending to one, since $nw_\Sigma\ge\log n$.

\paragraph{A constant threshold near the weak subspace.}
For the lower bound we restrict the search to a neighborhood of
the weak subspace. Its width should balance the increase in area
against the decrease in threshold. The volume of a transverse
ball of radius $r$ scales as $r^d$. Multiplying this factor by the
exponential in the angular integral with $\gamma$ set to one gives
a function of $r$ maximized at the radius given by $r_0^2=b/(qT^2)$.
Let $E=\{v\in S^n:r(v)\le r_0\}$. Throughout $E$ it suffices to
meet the common threshold $\widehat T=T\sqrt{1-r_0^2}$.
Write $S_E=\sigma_n(E)$, $\widehat p=\tail(\widehat T)$ and
$\widehat q=M\widehat p/n$. The same beta density gives
\begin{align*}
 \log S_E
 &=\log\frac{\Gamma(N/2)}{\Gamma(k/2)\Gamma(1+d/2)}
       +d\log r_0+O(nr_0^2),\\
 \frac{\log S_E}{n}
 &=-b\log T-\frac b2\log q-\frac\rho2\log\rho
       +O\bigl((\log n)/n+r_0^2\bigr).
\end{align*}
Integrating $x\le\phi(x)/\tail(x)\le x+1/x$ from $\widehat T$ to $T$
gives $\widehat q=q+b/2+O(1/q+1/T^2)$. Combining the changes in load
and area gives
\[
 \Delta_E=\widehat q-\log(\widehat T\widehat q)-c_*
              -n^{-1}\log S_E=q-q_\Sigma+O(w_\Sigma).
\]
Lowering the threshold adds $b/2$ to the load to leading order.
This accounts for the term $-b/2$ in $q_\Sigma$.

\paragraph{Pairs inside the region.}
With a constant threshold, restricting the search affects only
the angular measure in the second moment calculation. Use the
weight $H$ of Section~\ref{choice} with $N$ selected rows, tangent
dimension $n$, threshold $\widehat T$ and parameters
\[
 h=1/\widehat q,\qquad B=1/w_\Sigma,\qquad
 \delta=D/B^2,\qquad U=\widehat T-B\delta h/\widehat T ,
\]
where $D$ is the constant in Section~\ref{near}.
Set $V_E=S_E^{-1}\int_E H\,\dd\sigma_n$. The first moment calculation
gives $\E V_E=1-o(1)$ since $n/B\ge\log n$. The load need not satisfy
the hypotheses of Lemma~\ref{plant}, so we use the estimates from
its proof before integrating over directions.

For pairs at angle $\theta\le Bh/\widehat T$, put the weights in decreasing
order by symmetry on $E^2$ as in Section~\ref{near}. Fix the first
direction and allow the second to range over the whole sphere
subject to the same angular cutoff. By rotational invariance the
resulting expectation is independent of the first direction.
Consequently the restriction to $E$ costs just one factor $S_E^{-1}$
relative to Section~\ref{near}.

To check the bounds used there, observe that $h\widehat q=1$ and
$\widehat q\widehat p=o(1/B)$. The estimate for $\widehat q$ gives
$\widehat q=L+(1-b/2)\log L+c_*-(\rho/2)\log\rho+o(1)$.
Thus $\widehat q>L$ eventually and
$hB^2=1/(\widehat q w_\Sigma^2)\le L/\widehat q<1$.
This also holds for the reduced parameters used below. The simplex
estimate \equationref{simplex}, the survival bound on each annulus and
the Jacobian calculation then bound the contribution by
\[
 \frac{(1+\log n)N^{3/2}}{n\delta}
          \exp\{n(\Delta_E+O(1/B))\}.
\]
The logarithm of the prefactor is $O(\log n)$. From now on assume
$\Delta_E\le-K_2w_\Sigma$ with $K_2$ large enough for this
contribution to vanish. At the lower load this holds for
sufficiently large $K_1$.

Set $J=\sqrt{48\log\widehat q}$ and use the same enlargement up to
angle $J/\widehat T$. In the variable $z=\widehat T\theta/h$ the
angular density is bounded by
$O(\sqrt n)(h/\widehat T)^n z^{n-1}/S_E$.
For $B\le z\le J/h$ the shared rows in \equationref{capacity-pairs}
contribute $O(B/\sqrt z)$ to the logarithm divided by $n$ since
$N/M=O(h\widehat p)$. Recall that $C_U(\theta)$
is the joint probability of staying below $U$ divided by the product
of the two marginal probabilities. The derivative estimate in
Section~\ref{far} gives
\[
 (M/n)\log C_U(\theta)
 \le\widehat q+O(1/B)-c\min(z,1/h)
\]
for some $c>0$. Since $\widehat q-\log(\widehat T/h)-n^{-1}\log S_E
=O(1)$, the logarithm of the integrand divided by $n$ is at most
\[
 O(1)+\log z-c\min(z,1/h)+O(B/\sqrt z).
\]
On $[B,1/h]$ this is at most $-cz/2$ eventually. On $[1/h,J/h]$
it is at most $-c/(2h)$ since $\log(J/h)=o(1/h)$. Both integrals
tend to zero.

At larger angles we avoid the factor $S_E^{-1}$ by projecting two
independent uniform directions in $E$ onto the weak subspace. After
normalization their projections are independent and uniform on
$S^m$. Each direction moves through an angle of at most
$\arcsin r_0$, so the angle between the projections differs from
$\theta$ by at most $2\arcsin r_0$.

In applying Section~\ref{far}, the score correlation is $\cos\theta$.
Here $\rho$ denotes the dimension fraction. Recall that $Q(\theta)$
bounds the ratio of the joint score density to the product density
on the selected strip. For $\theta\ge J/\widehat T$, \equationref{sum}
and the density bound in Section~\ref{far} give
$\log C_U\le C\widehat p\,\widehat q^{-5}$ and
$Q(\theta)\le C(1+\widehat q^{-6}/\widehat p)$, using
$U^2=\widehat T^2-O(h/B)$. Hence \equationref{capacity-pairs} is at most
$\exp(o(n))$. Up to $\theta=\widehat T^{-1/2}$ the cap bound on
$S^m$ gives angular mass at most
$(C\widehat T^{-1/2})^m=\exp(-nL/2+O(n))$. This contribution
vanishes even for bounded $m$.

On $[\widehat T^{-1/2},\pi/3]$ the same estimates bound the pair
expectation by $\exp(n e^{-c'\widehat T})$ for some $c'>0$.
The weak projections give angular mass $O(e^{-c''m})$ for some
$c''>0$. This mass need not vanish for bounded $m$, so we estimate
only the excess over one. Since $n/m=\log T/L$, we have
$n e^{-c'\widehat T}=o(m)$. Write $n e^{-c'\widehat T}=\epsilon m$
with $\epsilon\to0$. Using $e^x-1\le xe^x$ for $x\ge0$, the integral
of the excess is at most $C\epsilon m e^{-(c''-\epsilon)m}=O(\epsilon)$
uniformly in $m\ge1$.

On $[\pi/3,\pi]$ Section~\ref{far} gives the bound
$\exp(n e^{-\widehat T^2/32})$ since $B\sqrt h\le1$.
The last two intervals have total mass at most one. Combining
the bounds and applying Cauchy--Schwarz gives
\[
 \E V_E^2\le\exp(n e^{-T^2/40})+o(1),\qquad
 \Prob(V_E>0)\ge\exp(-n e^{-T^2/40}-o(1)).
\]
Since $V_E>0$ gives a direction in $E$ with all scores at most
$\widehat T$, this proves the lower bound for $T^2\ge80\log n$.

\paragraph{Repair in weak coordinates.}
When $T^2<80\log n$ the probability bound may be small. We reserve
weak coordinates to correct violations. Appending a correction
in these coordinates leaves the transverse component unchanged,
and normalization can only decrease its length.

Set $\beta=1/2000$ and let $l$ be the least positive integer with
$2^l\beta T^2\ge4\log n$. Reserve disjoint blocks of weak coordinates
of sizes $d_j=\lceil n e^{-\beta T^2/2}2^{-j-1}\rceil$, $0\le j<l$.
As $2^l=O(\log n/T^2)$, the smallest block has size at least $n^{0.9}$
eventually. The total is $O(ne^{-\beta T^2/2})=o(m)$ since
$m/n=L/\log T$.

Write $n',m'$ for the reduced sphere dimensions. Put
$\eta=L^{-3/2}/T$ and use $T'=T-\eta$ in the preceding construction,
denoting all resulting parameters by primes. The relative change
in the tail is $O(L^{-3/2})$ and $|\rho'-\rho|=O(e^{-\beta T^2/2})$.
Since $|\log\rho|=O(\log\log T)$, we obtain
\[
 q'=q+O(L^{-1/2}),\qquad q_\Sigma'=q_\Sigma+o(L^{-1/2}),
 \qquad w_\Sigma'\sim w_\Sigma .
\]
Thus taking $K_1$ sufficiently large ensures
$\Delta_{E'}\le-K_2w_\Sigma'$ at the lower load.

Let $X$ be the matrix of unreserved columns and set
$\tau_0=T'\sqrt{1-(r_0')^2}$. The minimum residual
$F_X=\min_{v\in E'}\norm{(Xv-\tau_0\ind)_+}$ is 1-Lipschitz in the
Frobenius norm. The preceding lower bound on $\Prob(F_X=0)$ and
Gaussian concentration give $\E F_X\le\sqrt{2n'e^{-(T')^2/40}+o(1)}$.
As in Section~\ref{repair}, the upper tail bound and a countable
dense subset of $E'$ give a measurable choice of unit vector in
$E'$ with squared residual at most $n e^{-\beta T^2}$ with
probability tending to one.

Apply the corrections of Section~\ref{repair} with target
$\tau_*=\tau_0+\eta/2$, thresholds $\tau_j=\tau_*-(\eta/2)2^{-j}$
and half steps $g_j=\eta 2^{-j-3}$. Put $x_j=2^j\beta T^2$.
Since $\log(\eta^{-2}2^{3j})=O(\log T+j)=o(x_j)$ uniformly,
a squared residual of at most $n e^{-x_j}$ leaves at most
$n e^{-x_j}/g_j^2=o(d_j)$ rows to reset. When the least singular
value bound holds, the correction has squared norm at most
$4n e^{-x_j}/d_j\le g_j^2 e^{-x_j/3}$. Since $M/n\le e^{T^2}$,
the same residual estimate gives failure probability at most
$e^{-c d_j}+e^{-2x_j}$ at each step for some $c>0$.
These bounds sum to $o(1)$, and the final residual norm is at most
$n^{-3/2}<(\eta/2)2^{-l}$.

All scores are now at most $\tau_*$. Normalizing the concatenated
vector preserves this positive bound and leaves the norm of the
last $d$ coordinates at most $r_0'$. Since
$\tau_*\le T\sqrt{1-(r_0')^2}$, the normalized vector satisfies the
original constraints in the $v$ coordinates. This proves the lower
bound. Rounding the two row counts costs at most $p/n=o(w_\Sigma)$.
\end{proof}

\section{What the bounds determine}

When $L=\log T$ and $m=k-1$ grow together, several facets may describe
a single feasible region. The factor $\alpha(c)$ is the chance that
one distinguished facet survives the local comparison. At $c=1$ the
two-vertex test gives an upper bound on $C(1)$ in \equationref{absolute} of about
$0.510$. It gives no matching lower bound because it ignores the other
vertices and their mixtures.

Theorem~\ref{endpoint:both} takes the dimension limit at fixed $c>0$.
For $L=o(m)$ we would need error estimates uniform in $L/m$.
Theorem~\ref{necessary} gives a one-sided bound in this regime
without identifying a nondegenerate centering. The covariance estimate
in Theorem~\ref{full-capacity} requires $(k-1)\log T/(N-1)\to\infty$.

\paragraph{Formal verification.}
The \href{https://github.com/SamPetkov/spherical-perceptron/blob/main/PROOFS.md}{companion proof guide} links all eleven numbered results to Lean.
The fixed-ratio proof uses the probability $\alpha(c)$ and covers both
endpoint bounds. The decimals in Section~\ref{ratio:examples} are
numerical evaluations of the analytic bounds.

\paragraph{AI assistance.}
OpenAI models assisted with the proofs, verification and writing.
Gemini 4 Neon XHigh reviewed the counting and projection arguments,
helped estimate the shift and drafted Lean proofs of rotation identities.
Dot and Hermes also contributed Lean proofs. GLM-5.3 through Hermes
checked the centering algebra in \equationref{absolute}.

\clearpage
\appendix
\section{The leading correction at large ratios}\label{app:large}

At any finite $c$, a second vertex can give an improvement even
when the first fails. To prove the first assertion of
Theorem~\ref{endpoint:both}, we show that the first vertex alone
accounts for the leading term as $c$ grows. We take $m\to\infty$
at fixed $c$ and use the limiting vectors $v_i$ and scores $Z_{ji}$
of Section~\ref{ratio:local}, where $\nu=\sqrt{2/\pi}$.

Rescale the vertices to keep the rate of the row tests fixed.
Conditional on an early first arrival, the remaining vertices then
typically have small norms. Every convex combination lies close to
the segment from zero to the first vertex. A row that strictly
excludes this vertex excludes the whole segment away from zero,
but the margin vanishes at zero. We therefore treat short vectors
separately.

\begin{proof}
Write $b_i=\xi_i v_i$, where $\xi_i$ are the vertex arrival times
in the limiting model. The vectors $b_i$ have Gram array
$\mathcal B$ and can be chosen independently of these times.
Set $\rho=\nu^2/c$. The rescaled arrivals $\lambda_i=c\xi_i$ have
rate $\rho$ and the rescaled row arrivals $t_j=c s_j$ have rate
one, as in Section~\ref{ratio:examples}. Indeed the expected
number of $t_j$ up to $t$ is $c(t/c)=t$.

Put $x_i=b_i/\lambda_i=v_i/c$ and $G_j(x_i)=Z_{ji}/c$. On each
finite span we extend the scores by linearity. For a representation
$x=\sum_i a_i x_i$ with coefficients in $\mathcal A$, the set of
nonnegative sequences of total mass at most one, set
$G_j(x)=\sum_i a_iG_j(x_i)$ using the
continuous coefficient maps of Section~\ref{ratio:local}. We keep
the representation with the vector throughout, so we need no
bounded Gaussian linear functional on $\ell^2$. With $V(a)=c x$,
the row test becomes
\[
  2Z_j(a)<s_j\norm{V(a)}^2
  \quad\Longleftrightarrow\quad
  2cG_j(x)<(t_j/c)c^2\norm x^2 .
\]
Dividing by $c$, we see that the event of probability $1-\alpha(c)$
is the existence of a witness satisfying
\begin{equation}\label{sparse}
  x=\sum_i a_i x_i,\quad a\in\mathcal A,\qquad
  \norm{x}>0,\qquad
  2G_j(x)<t_j\norm{x}^2\quad\text{for all }j
\end{equation}
for some choice of coefficients.
Only the vertex arrival rate varies with $c$. For $H$ with the
$\chi_3$ law, $\E\norm{b_i}=\E[1/H]=\nu$. Bounding the probability
of a vertex of length at least $r$ by the expected number of such
vertices gives
\begin{equation}\label{maxprob}
 \Prob\{\sup_i\norm{x_i}\ge r\}
 \le \rho\int_0^\infty\Prob\{\norm{b_1}\ge rl\}\,\dd l
 =\rho\nu/r .
\end{equation}
We used only that the lengths $\norm{b_i}$ have the same distribution
and are independent of the arrivals.

\paragraph{Small witnesses.}
A short witness must pass many row tests even after we normalize
it to unit length. We use these tests to show that
\begin{equation}\label{smallw}
 \lim_{d\downarrow0}\limsup_{\rho\downarrow0}\rho^{-1}
 \Prob\{\text{\equationref{sparse} holds with }0<\norm{x}\le d\}=0 .
\end{equation}
Suppose $r\le\norm{x}\le2r$ and put $w=x/\norm x$.
Each of the $n$ rows with $t_j\le1/r$ requires $G_j(w)<1$.
Let $A$ collect these evaluations. Choose a small positive constant
$\delta$ and let $\Pi_h$ project orthogonally onto the span of
the first $h=\lfloor\delta/r\rfloor$ vertices. Write $w=w_0+w_1$
for the projection and the orthogonal remainder. Take $r$ small
enough that $h\ge5$.

Conditional on the vertices, except with probability $Ce^{-a/r}$
for some $a>0$, we have $n\ge1/(2r)$ and no such $w$ can satisfy
both $\norm{w_1}\le\epsilon$ and $\norm{Aw_1}\le\epsilon\sqrt n$
for sufficiently small fixed $\epsilon>0$. The count follows from
the Poisson lower tail. Given this count, the net argument in the
proof of Lemma~\ref{annuli} applies since $h\le 2\delta n$ and the
upper bound on the row scores is smaller here. By convexity a
witness in this range requires a vertex of length at least $r$.
Integrating the conditional error bound over these configurations
and using \equationref{maxprob} gives at most $C\rho e^{-a/r}/r$.

It remains to control the orthogonal remainder. For $i>h$ the
projection identity in \equationref{schur} gives
$\norm{(I-\Pi_h)x_i}\stackrel{\rm law}{=}1/(\lambda_i\chi_{h+3})$
with independent factors. Apply the identity to the finite Gram
array through index $i$, using coordinate vectors in place of
the $a_i$. Since $\lambda_i$ has the gamma law of shape $i$ and
rate $\rho$,
\[
 \sum_{i>h}\E\norm{(I-\Pi_h)x_i}^4
 =\frac{\rho^4}{(h+1)(h-1)}
     \sum_{i>h}\frac{1}{(i-1)(i-2)(i-3)(i-4)}
 \le C\rho^4 h^{-5}.
\]
Conditional on $n\ge1$, applying $A/\sqrt n$ to the projected
vectors increases this fourth moment bound by at most a factor of
three, as in \equationref{fourth}. Subtracting the finite-dimensional
projection preserves continuity of the evaluations in the
coefficients. The remainder for $x$ and its scores are therefore
convex combinations with the same weights. Since normalization
divides by at least $r$, convexity and Markov's inequality bound
the probability of either large remainder by
$C\rho^4h^{-5}r^{-4}\le C'\rho^4r$. Summing the two error bounds
over $r=d/2,d/4,\ldots$ gives
$O(\rho d^{-1}e^{-a'/d}+\rho^4d)$ for some $a'>0$,
which proves \equationref{smallw}.

\paragraph{Witnesses of length at least $d$.}
Fix $d>0$. As in \equationref{maxprob}, the probability of such a witness
with $\lambda_1>K$ is at most $\rho\,\E[(\norm{b_1}/d-K)_+]$.
The coefficient of $\rho$ tends to zero as $K$ grows since the first
moment is finite.

For $0<l\le K$ condition on $\lambda_1=l$. Couple the remaining times
by setting $\lambda_i=l+\Gamma_{i-1}/\rho$, where $\Gamma_i$ are
unit-rate arrivals. Keep the Gram array, row arrivals and Gaussian
evaluations fixed. As $\rho$ decreases to zero, almost surely
\[
  \sup_{i\ge2}\norm{x_i}\to0,\qquad
  \sup_{i\ge2}|G_j(x_i)|\to0\quad\text{for each }j .
\]
Indeed $\Gamma_i/i\to1$, and the series with terms
$i^{-2}\norm{b_i}^2$ and $i^{-2}|G_j(b_i)|^2$ have finite
expectations and hence converge almost surely.

Suppose $x_1$ fails a row test. Equality has probability zero for
each row, so almost surely some row satisfies
$2G_j(x_1)>t_j\norm{x_1}^2$. Along the segment from zero to $x_1$
the score grows linearly and the squared norm grows quadratically.
Thus the same row excludes every $u x_1$ with $0\le u\le1$ and
$\norm{u x_1}\ge d/2$, with a uniform strict gap by compactness.

For any convex combination, the two suprema above bound the errors
in the vector and its score when we discard all but the first term.
For small enough $\rho$, any combination of length at least $d$ must
therefore have its first term in the excluded part of the segment,
and the error is too small to close the gap. If the segment has
length less than $d/2$, the norm bound alone suffices.
Consequently, conditional on $l$, the upper limit of the probability
of such a witness is at most the probability that $x_1$ passes all
the tests. Given $b_1$, the number of rows excluding this vertex is
Poisson with mean $\nu l/\norm{b_1}$ by the one-vertex calculation.

Integrate against $\rho e^{-\rho l}\dd l$ on $(0,K]$ and divide by
$\rho$. Apply the reverse Fatou lemma on this bounded interval
and then let $K\to\infty$ using the tail estimate above. Finally,
\equationref{smallw} allows us to let $d\downarrow0$, giving
\[
 \limsup_{\rho\downarrow0}\frac{1-\alpha(c)}{\rho}
 \le \int_0^\infty\E e^{-\nu l/\norm{b_1}}\,\dd l
 =\frac{\E\norm{b_1}}{\nu}=1 .
\]
Conversely, $x_1$ itself is a witness whenever it passes.
Dividing its success probability by $\rho$ gives the same integral
with the extra factor $e^{-\rho l}$. This integral tends to one by
monotone convergence. The two bounds agree, and expanding the
logarithm at one gives the asserted logarithmic asymptotic.
\end{proof}

\section{The size of the shift at small ratios}\label{app:small}

As $c$ decreases to zero, improvement becomes likely. To prove
the second assertion of Theorem~\ref{endpoint:both}, we bound
the probability $\alpha(c)$ of no improvement from above and below
by exponentials in $1/c$.

In \equationref{sparse}, vertices now arrive at the high rate $\rho=\nu^2/c$
while the row arrivals $t_j$ still have unit rate. For the upper
bound we seek a witness among combinations of the first few
vertices. For the lower bound we delay the vertices and require
enough rows at each length scale to exclude every possible witness.
Constants denoted by $C$ and $\kappa$ may change between estimates.

\subsection{Finding a witness by varying the signs}

\begin{proof}[Proof of the upper bound]
We first find a radius at which the convex hull contains every
direction in the positive cone of the chosen vertices. We can then
choose the direction using the row scores.

Fix a small constant $\delta>0$ and let $n=\lfloor\delta\rho\rfloor$.
Choose orthonormal coordinates in the span of $b_1,\ldots,b_n$.
The Gram matrix of these vectors has the law of $(XX^\top)^{-1}$
for a standard Gaussian matrix $X$ of size $n\times(n+2)$.
Except with probability $C e^{-\kappa n}$, we have
$\lambda_n\le 2n/\rho$ and $\norm{X}_{\rm op}\le C_0\sqrt n$.
The first bound follows from the gamma upper tail. For the second,
apply the chi-square upper tail to $\norm{X^\top u}^2$ on a
$1/2$-net of the unit sphere of size at most $5^n$, taking $C_0$
sufficiently large. The resulting lower bound on the smallest
eigenvalue of the Gram matrix controls the coefficient norm.
Thus every unit vector $w=\sum_{i\le n} p_i b_i$ with $p_i\ge0$
satisfies
\[
  \sum_{i\le n}p_i\lambda_i
   \le \lambda_n\sqrt n\,\norm{p}
   \le 2C_0 n^2/\rho .
\]
Set $R=\rho/(2C_0 n^2)$. Since $b_i=\lambda_i x_i$, this places
$Rw$ in the convex hull of $0,x_1,\ldots,x_n$.

\paragraph{Counting the sign regions.}
To keep the search region convex, we replace the unit norm
condition by a linear inequality and normalize afterwards. Take an
independent uniform axis $a$ on the unit sphere of the span and,
for finite $J$, consider the open convex set
\[
 D=\{y:a\cdot y>1,\ G_j(y)<Rt_j/4\ \ (1\le j\le J)\}.
\]
Each point $y$ in $D$ has norm greater than one. If its coefficients
in the basis $(b_i)$ are positive, then $w=y/\norm y$ has positive
coefficients and $G_j(w)<Rt_j/4$ for the first $J$ tests. The factor
of four leaves room to pass to the limit in $J$.

Prescribing a sign for each coefficient defines an open sign region.
The number of such regions meeting $D$ equals
\[
  \sum_{I\subseteq\{1,\ldots,n\}}
       \ind_{\{D\cap \operatorname{span}(b_i:i\in I)\ne\varnothing\}} .
\]
Insert the coordinate hyperplanes one at a time. An existing
region meeting $D$ splits into two regions meeting $D$ precisely
when its intersection with $D$ meets the new hyperplane, by
openness and convexity. The number of splits is therefore the
count for the arrangement restricted to that hyperplane. Induction
gives the formula, starting with one region if $D$ is nonempty.

All sign regions have the same probability of meeting $D$. Indeed,
changing row signs of $X$ preserves its law and conjugates the Gram
matrix by the corresponding sign matrix. The axis and the Gaussian
functionals are isotropic. Dividing the identity by $2^n$ and taking
expectations, we find that $D$ misses the positive region with the
same probability that it misses the span of a random subset $I$.
Here each index is included independently with probability $1/2$.
This argument requires no independence between the vectors $b_i$.

\paragraph{Intersection with the random span.}
Except with probability $Ce^{-\kappa n}$, the random span has
dimension $d\ge n/4$ and the projection of $a$ onto it has length
greater than $1/4$. The dimension bound follows from the binomial
tail. For the projection bound, represent the uniform axis by a
normalized Gaussian and apply chi-square tails.

In the random span take $e_1$ along this projection. Every vector
of the form $y=8e_1+u$, $u\perp e_1$, then satisfies the first
inequality defining $D$. In these coordinates write $g$ for the
scores along $e_1$ and $H$ for the matrix of scores on its orthogonal
complement in the span. With $b$ denoting the vector of cutoffs,
the row inequalities become
\[
  H u < b-8g,\qquad b=(Rt_j/4)_{j\le J},
\]
where $H$ is a $J\times(d-1)$ standard Gaussian matrix and $g$ an
independent standard Gaussian vector in $\R^J$. The cutoff vector
$b$ is distinct from the basis vectors $b_i$.

If the system is infeasible, the affine space of residuals misses
the open negative orthant. A separating normal must have nonnegative
coordinates and annihilate the columns of $H$. Thus infeasibility
requires a nonzero vector in
\[
  \ker H^\top\cap K,\qquad
  K=\{v\ge0:(8g-b)\cdot v\ge0\}.
\]

The cone $K$ depends on $g$ and the row arrivals and is independent
of $H$. To rule out a nonzero intersection, we compare its Gaussian
width in the unit ball with the square root of the number of columns
of $H$. We use Gordon's escape theorem \cite{gordon} in the form of
\cite[arXiv v2, Theorem~4.2, (4.3)]{pv}. For a cone $K$ independent
of $H$, let $h$ be a standard Gaussian vector and write
$w(K)=\E_h\sup_{v\in K,\,\norm v\le1}h\cdot v$. Conditional on $K$,
the minimum of $\norm{H^\top v}$ over its unit vectors is at least
$\sqrt{d-2}-w(K)-s$ except with probability $e^{-s^2/2}$, for $s>0$.
If the cone contains no unit vector, the intersection is trivial.

For $v\in K$ the term $(8g-b)\cdot v$ is nonnegative, so adding it
inside the supremum gives an upper bound. Maximizing over the
nonnegative unit ball and applying Jensen's inequality gives
$w(K)^2\le\E_h\sum_{j\le J}(h_j+8g_j-Rt_j/4)_+^2$.
Conditional Jensen and the exponential formula for a marked Poisson
process give, for $0<\theta<1/130$,
\[
 \E e^{\theta w(K)^2}
 \le \exp\left\{\frac4R\int_0^\infty
      \E\left[e^{\theta(Z-u)_+^2}-1\right]\dd u\right\},
 \qquad Z\sim N(0,65).
\]
Here we extended the nonnegative sum to all marks. The integral is
finite since it is at most $\E[Z_+e^{\theta Z^2}]$. As
$1/R\le 2C_0\delta n$, taking $\delta$ sufficiently small gives
$w(K)\le\sqrt n/8$ except with probability $e^{-\kappa n}$.
Taking $s=\sqrt n/8$ in Gordon's theorem now gives a strictly
positive lower bound for large $n$. Thus the probability of missing
the random span is exponentially small in $n$ uniformly in $J$.
By the counting identity the same bound holds for the probability
of missing the positive region.

The events that $D$ meets the positive region decrease with $J$.
On their intersection, compactness of the unit sphere gives a
convergent subsequence of directions. The limiting $w$ has
nonnegative coefficients and $G_j(w)\le Rt_j/4$ for every $j$.
Thus $x=Rw$ satisfies \equationref{sparse} with strict inequalities.
Adding the probability that the initial radius bound fails proves
the upper bound.
\end{proof}

\subsection{Excluding witnesses on all length scales}

\begin{proof}[Proof of the lower bound]
The longer a vector, the larger the scores allowed after
normalization. We first delay the vertex arrivals to limit the
lengths available to a witness. We then reserve a disjoint interval
of row arrivals for each range of lengths.

Set $M=K_0\rho$ with a large absolute constant $K_0$ to be chosen
last. With probability at least $e^{-M}/2$ the vertex arrivals
satisfy
\begin{equation}\label{delay}
  \lambda_i\ge (M+i)/(4\rho)\qquad(i\ge1).
\end{equation}
Indeed, the probability of no arrivals up to $M/\rho$ is $e^{-M}$.
Conditional on this event the arrival times are $(M+\Gamma_i)/\rho$
for unit-rate arrivals $\Gamma_i$. The bound holds automatically
for $i\le M$. For $i>M$ the sum of the lower tail probabilities
of $\Gamma_i$ at $i/2$ tends to zero.

Fix any such sequence. By the $\chi_3$ small-ball
bound, the probability of a vertex longer than $M$ is at most
$C(\rho/M)^3\sum_{i\ge1}(M+i)^{-3}=o(1)$. Outside this event,
convexity bounds the length of every possible witness by $M$.

\paragraph{How many tests are needed?}
For $k=1,2,4,\ldots$ consider witnesses with $1/k\le\norm x\le2/k$.
The rows arriving in $(k/2,k]$ require $G_j(w)<1$ for $w=x/\norm x$.
We will approximate all such directions by a finite list. Since the
probability of passing the tests in a fixed direction decreases
exponentially with the number of tests, we choose this number to
dominate the logarithm of the list size. Require at least
\[
  n=n_k=
  \begin{cases}
    \lceil A_0 k(1+\log(M/k))\rceil & k\le M,\\
    \lfloor k/4\rfloor & k>M
  \end{cases}
\]
rows in that interval, for an absolute constant $A_0$ to be chosen.
To cover $1\le\norm x\le M$, also require $n_1$ rows in $(0,1/M]$.
Each of these scores must again be below one at $w$. We may use
the same approximation as for $k=1$, since $1/\norm x\le1$.

The intervals are disjoint for large $M$, so the counts are
independent. All requirements hold together with probability at
least $\exp(-C_{A_0}M)$. Indeed for $k\le M$ use the Poisson
probability of exactly $n_k$ arrivals. Its negative logarithm is
at most $k/2+n_k\log(2n_k/k)$. Grouping the values of $k$ by
comparison with $2^{-j}M$ gives a sum of $O_{A_0}(M)$ since
$\sum_{j\ge0}2^{-j}(1+j)\log(2+j)<\infty$.
The extra interval contributes $O_{A_0}((\log M)^2)$ to the negative
logarithm. For $k>M$ the Poisson lower tail bounds the sum of the
failure probabilities by $o(1)$. Condition on the required counts
and use just the first $n$ rows in each interval.

\paragraph{A finite list for one scale.}
Write $A$ for the selected Gaussian evaluations. We choose a list
from the vertices before seeing $A$ so that a union bound applies
to the scores of the list members. To transfer these estimates to
nearby directions $w$, we must control errors both in the vectors
and in their scores. We therefore use the norm
\[
 \norm{v}_A=\bigl(\norm v^2+\norm{Av}^2/n\bigr)^{1/2}.
\]
This is the norm of the pair consisting of a vector and its
evaluations, with the latter divided by $\sqrt n$. The vertices
and their finitely many evaluations tend to zero, so all convex
combinations below converge in this product Hilbert space.

Fix $0<\epsilon<1/4$. For a fixed list member $v$ of norm at least
$1-\epsilon$, the probability that a single score exceeds $2$ is at
least $p_0=\tail(8/3)>0$. Except with probability $e^{-\kappa n}$,
at least $p_0 n/2$ scores exceed $2$, for some absolute $\kappa>0$.
An admissible direction has all scores below one, so each of these
coordinates contributes more than one to the squared error in the
unscaled scores. Choose $\epsilon^2<p_0/2$. Then such a list member
cannot be within $\epsilon$ in $\norm{\cdot}_A$ of any admissible
$w$. A member of norm below $1-\epsilon$ is already too far from
the unit sphere. By the union bound a list of size at most
$e^{\kappa n/2}$ suffices, provided it approximates every possible
$w$ outside a small exceptional event.

We construct separate lists for the projection onto the first few
vertices and for the orthogonal remainder. Let
$h=\lfloor\delta_0 n\rfloor$ with small fixed $\delta_0>0$ and write
$w=w_0+w_1$ using the projection $\Pi_h$ of Appendix~\ref{app:large}.
A Euclidean $\epsilon/10$-net on the unit ball of this span
approximates $w_0$ to within $\epsilon/2$ in $\norm{\cdot}_A$
whenever the restricted operator norm of $A$ is at most $4\sqrt n$.
The Gaussian net bound gives this estimate except with probability
$Ce^{-\kappa' n}$. Choose $\delta_0$ small enough that the logarithm
of the size of this first list is at most $\kappa n/4$.

\paragraph{The projected tail.}
Group the remaining vertices according to the lower bounds on
their arrival times. Put $N=M+h$. For $\ell=0,1,\ldots$ group the
indices $i>h$ with $2^\ell N\le M+i<2^{\ell+1}N$. Except with
probability $Ce^{-\kappa' h}$, every index in every group at this
scale satisfies
\begin{equation}\label{block}
 \norm{(I-\Pi_h)x_i}_A\le
      C\,\frac{\rho}{N\sqrt h}\,2^{-\ell/2}.
\end{equation}
By the projection formula the Euclidean length of a projected
vertex has law $1/(\lambda_i\chi_{h+3})$. Passing to the norm of
the pair multiplies this length by an independent factor with law
$(1+\chi_n^2/n)^{1/2}$. Its $(h+3)$-rd moment is at most
$C_1^{h+3}$ by the gamma moment formula since $h\le n$.
The chi density gives $\Prob(\chi_p\le t)\le(C_2t/\sqrt p)^p$.
Combining this estimate with \equationref{delay} and increasing $C$
in \equationref{block}, we bound the failure probability at any one index
by $(2^{-2-\ell/2})^{h+3}$. There are at most $2^{\ell+1}N$ indices
in the group. Summing the resulting bounds over all groups gives
the stated probability once $h\ge C_3\log N$. Having fixed
$\delta_0$, choose $A_0$ sufficiently large to ensure this for
$k\le M$. For $k>M$ it holds automatically for large $M$.

\paragraph{Approximating mixtures.}
Since $1/\norm x\le k$, the remainder $w_1$ is a convex combination
of zero and the vectors $k(I-\Pi_h)x_i$. The contribution from any
one group is itself a convex combination of the vectors in that
group and zero. By \equationref{block} each of these vectors has norm at
most $R_0 2^{-\ell/2}$ in the product space, where
$R_0=Ck\rho/(N\sqrt h)$.

For vectors of norm at most $R'$, any convex combination can be
approximated by the mean of $l$ of the vectors, allowing repetitions,
to within $R'/\sqrt l$. This is the Hilbert space case of the
empirical approximation argument discussed in \cite{barman}.
Indeed, draw independently with probabilities given by the
coefficients. The expected squared error of the sample mean is
the variance of one draw divided by the sample size, so some
sample attains the stated accuracy.

The bound on the norms allows smaller samples in later groups.
Set $L=C_\epsilon R_0^2$ and
$l_\ell=\lfloor L2^{-\ell/2}\rfloor$. Include all possible means
of $l_\ell$ vectors, using only zero if $l_\ell=0$. Each group then
contributes error at most $\sqrt{2/C_\epsilon}\,2^{-\ell/4}$, even
when the sample size is zero. Choose $C_\epsilon$ so the sum of
these errors is below $\epsilon/2$. The best choice of means can
depend on $A$, but the list of all possible sums is fixed before
$A$ is drawn.

The order of the draws does not affect a mean. Counting multisets
therefore bounds the logarithm of the number of sums by
\[
 \sum_{\ell:\,l_\ell>0}l_\ell
   \log\!\left(e+\frac{C2^\ell N}{l_\ell}\right)
 \le C' L\bigl(1+\log_+(N/L)\bigr),
\]
where $\log_+ x=\max(0,\log x)$. The inequality follows by summing
$2^{-\ell/2}(1+\ell)$. To compare this bound with the number of
tests, observe that $h$ is at least a fixed multiple of $k$ and
$N\ge K_0\rho$. Thus $L\le C'' k/K_0^2$, and
$N\le C_{A_0}(M+k)$. Since $u(1+\log_+(N/u))$ increases with $u$,
the last display is at most
\[
  C'''_{A_0}\,\frac{k}{K_0^2}
       \bigl(1+\log K_0+\log_+(M/k)\bigr).
\]
The constant depends on the fixed $A_0$ and is independent of
$K_0$. Choose $K_0$ last so that this bound is at most $\kappa n/4$
at every scale. Adding each member of the first list to each member
of the second gives the required list. Its logarithmic size is at
most $\kappa n/2$ and the two approximation errors sum to at most
$\epsilon$.

The failure probabilities $Ce^{-\kappa' h}+Ce^{-\kappa n/2}$, with
smaller positive constants if needed, sum to $o(1)$ over the dyadic
scales and the extra interval. Indeed for $k\le M$ there are
$O(\log M)$ scales and $n\ge A_0\log M$, while for $k>M$ the counts
grow geometrically. Adding the $o(1)$ probability of a vertex longer
than $M$ still gives $o(1)$. Thus conditional on the arrival
requirements, the probability of no witness is at least $1/2$ for
large $M$. Multiplying by the probabilities of the two independent
arrival requirements gives $\alpha(c)\ge e^{-C M}$, as desired.
\end{proof}

\end{document}